\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=25mm,top=22mm,bottom=22mm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{mainresult}{Theorem}

\newtheorem{maincor}[mainresult]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Homeo}{\mathrm{Homeo}}
\newcommand{\Diff}{\mathrm{Diff}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Top}{\mathrm{Top}}

\newcommand{\U}{\mathrm{U}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\res}{\mathrm{res}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\germ}{\mathrm{germ}}
\newcommand{\rot}{\mathrm{rot}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}

\title{Fixed-base unboundedness of characteristic classes\\
for flat \(C^0\) sphere bundles}
\author{Nuutti Kuosa\\[-0.2em]
  {\small \href{https://orcid.org/0009-0003-4770-6289}{ORCID 0009-0003-4770-6289}}}
\date{}
\hypersetup{
  pdftitle={Fixed-base unboundedness of characteristic classes for flat C0 sphere bundles},
  pdfauthor={Nuutti Kuosa}
}

\begin{document}
\maketitle
\vspace{-0.8em}

\begin{abstract}
We prove that for every \(n\ge 3\) and every even degree \(2d\ge 4\), there exists
a single closed connected oriented smooth \(2d\)-manifold \(M^{2d}\) and a single
one-parameter family of representations
\(\widehat\gamma_\ell\colon\pi_1(M^{2d})\to\Homeo_0(S^n)\) (\(\ell\in\Z\)) on
which every cohomology class \(\alpha\in H^{2d}(B\Homeo_0(S^n)^\tau;\R)\) whose
restriction to \(B\SO(n+1)\) is nonzero evaluates as a nonconstant polynomial in
\(\ell\), and is therefore unbounded over the single fixed base \(M^{2d}\).
In particular, this resolves negatively the fixed-base formulation of Ghys's
Problem~F.1.1 and answers the fixed-base refinement raised in
Fournier-Facio--Monod--Nariman (Remark~5.4) for the sphere-bundle classes considered here.
For \(n=3\), combining this with
Thurston--McDuff and Cerf--Hatcher shows that the comparison map
\(H^\bullet_b(\Homeo_0(S^3)^\delta;\R)\to H^\bullet(\Homeo_0(S^3)^\delta;\R)\) is
zero in all positive degrees, answering Monod--Nariman's Question~7.4 negatively
for \(S^3\). For \(n=2\), an elementary lifted circle-rotation action fixing two
poles yields fixed-\(4\)-manifold unboundedness of \(p_1\) for flat \(C^0\)
\(S^2\)-bundles and of \(e^2\) for flat \(C^0\) \(\R^2\)-bundles, while higher
powers \(p_1^k\) (\(k\ge 2\)) on \(S^2\) remain open and are reduced to a concrete
homology vanishing problem.

The core mechanism is a self-similar \(b\)-ary tree swindle with rational weights
proving the tensor-power acyclicity
\(H_k(\Homeo_c(\R^d);C_c(\R^d,\R)^{\otimes_{\Q} r})=0\) for all \(d,r\ge 1\) and
\(k\ge 0\). On the boundary-germ fiber-rotation subgroup
\(G_{\rot}^{\germ}\le\Homeo_0(S^3)\), which preserves the Clifford torus and one
Hopf circle while moving the other, this yields a full rational homology
isomorphism with the boundary group \(G_{S^1}\), allowing strict fiber-rotation
scaling endomorphisms \(\mu_\ell\) to amplify characteristic numbers polynomially
over a fixed base.
\end{abstract}



%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Introduction}\label{sec:intro}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

For flat oriented circle bundles over a closed oriented surface \(\Sigma_g\), the
Milnor--Wood inequality \cite{Mil58,Woo71} bounds the Euler number in terms of the
base topology:
\[
  \bigl|\langle e(E),[\Sigma_g]\rangle\bigr|
  \;\le\; \max(0,2g-2)
  \;=\; \frac{1}{2}\|\Sigma_g\|,
\]
where \(\|M\|\) denotes Gromov's simplicial volume \cite{Gro82}. In Gromov's
formulation, this reflects the fact that the universal Euler class
\(e_{S^1}\in H^2(\Homeo_0(S^1)^\delta;\R)\) is \emph{bounded}, i.e.\ lies in the
image of the comparison map from bounded cohomology
\(c\colon H^2_b(\Homeo_0(S^1)^\delta;\R)\to H^2(\Homeo_0(S^1)^\delta;\R)\)
\cite{Ghy87,Fri17}. In higher dimensions, linear flat \(\R^{2m}\)-bundles obey an
analogous universal Milnor--Wood bound: by Sullivan \cite{Sul76} and Smillie
\cite{Smi}, the linear Euler class is bounded, and by Bucher--Monod \cite{BM12}
its exact norm is \(2^{-2m}\).

For nonlinear flat sphere bundles, the picture changes dramatically. In
Problem~F.1.1 of Langevin's 1992 foliation problem list \cite[Problem~F.1.1]{Lan94},
\'Etienne Ghys asked whether the Euler numbers of flat oriented \(S^3\)-bundles
over a \emph{fixed} closed oriented \(4\)-manifold \(M\) are bounded by a constant
depending only on \(M\). As a possible approach, he suggested asking whether the universal Euler class
\(e_{S^3}\in H^4(\Homeo_0(S^3)^\delta;\R)\) is bounded. In a landmark paper, Monod
and Nariman \cite[Theorem~1.8]{MN23} proved that
\(H^4_b(\Homeo_0(S^3)^\delta;\R)=0\), showing that \(e_{S^3}\) (and \(p_1\)) are
unbounded classes. Subsequent breakthroughs established class-level unboundedness
for further sphere and Euclidean bundle invariants: Zhou \cite[Theorem~0.1]{Zho24}
states that \(\Diff^r_+(S^n)\) is boundedly acyclic for all \(n\ge 4\) and
\(1\le r\le\infty\),
and Fournier-Facio, Monod, and Nariman (with an appendix by Kupers)
\cite{FFMN26} proved bounded acyclicity of \(\Homeo_+(\R^n)\) and \(\Diff^r_+(\R^n)\),
deducing unboundedness of topological Pontryagin classes in
\(H^*(\Homeo(S^n)^\delta;\R)\) (\cite[Theorem~M]{FFMN26}).

\subsection*{Unboundedness vs.\ fixed-base unboundedness}

Recall that a cohomology class \(\alpha\in H^m(G;\R)\) of a discrete group \(G\) is
\emph{unbounded} if it does not lie in the image of the comparison map
\(c\colon H^m_b(G;\R)\to H^m(G;\R)\). Geometrically, by
\cite[Proposition~5.3]{FFMN26}, for \(m\ge 4\) and \(G\le\Homeo(F)^\delta\),
unboundedness yields a sequence of closed connected oriented \(m\)-manifolds
\(N_i\) and flat \(F\)-bundles \(E_i\to N_i\) with
\(|\langle\alpha(E_i),[N_i]\rangle|/\|N_i\|\to\infty\), where the base manifolds
\(N_i\) may vary with \(i\). By contrast, call \(\alpha\in H^m(G;\R)\)
\emph{fixed-base unbounded} if there exist a \emph{single} closed connected
oriented smooth \(m\)-manifold \(M\) and a sequence of homomorphisms
\(\rho_i\colon\pi_1(M)\to G\) such that
\(|\langle\rho_i^*\alpha,[M]\rangle|\to\infty\).

Fixed-base unboundedness always implies unboundedness (by Gromov's pairing bound
\(|\langle\rho^*c(\beta),[M]\rangle|\le\|\beta\|_\infty\|M\|\), which forces
bounded values on any fixed \(M\), even when \(\|M\|=0\)), but the converse fails
in general.

\begin{example}[Unbounded does not imply fixed-base unbounded]\label{ex:kneser}
Let \(G:=\ast_{k\ge 2}\pi_1(\Sigma_k)\) be the free product of closed orientable
surface groups of all genera \(k\ge 2\), and let
\(c:=\sum_{k\ge 2}k^2\,r_k^*\omega_k\in H^2(G;\R)\cong\prod_{k\ge 2}H^2(\Sigma_k;\R)\),
where \(r_k\colon G\to\pi_1(\Sigma_k)\) retracts onto the \(k\)-th factor and
\(\langle\omega_k,[\Sigma_k]\rangle=1\). Then \(c\) is unbounded, because
\(\langle c,[\Sigma_k]\rangle=k^2\) while \(\|\Sigma_k\|=4k-4\). However, for any
fixed genus \(g\ge 2\) and any homomorphism \(\rho\colon\pi_1(\Sigma_g)\to G\),
every map \(f_k\colon\Sigma_g\to\Sigma_k\) inducing \(r_k\circ\rho\) satisfies
Kneser's inequality \(|\deg f_k|\le (g-1)/(k-1)\) \cite{Kne30}, forcing
\(\deg f_k=0\) for all \(k>g\) and hence
\(|\langle\rho^*c,[\Sigma_g]\rangle|\le\sum_{k=2}^g k^2(g-1)/(k-1)<\infty\).
An analogous example in degree \(4\) uses a free product of closed hyperbolic
\(4\)-manifold groups \(\pi_1(N_k)\) with \(\|N_k\|\to\infty\) and weights
\(c_k\) satisfying \(c_k/\|N_k\|\to\infty\), together with Gromov's simplicial
volume degree bound \cite{Gro82}.
\end{example}

Although survey literature describes Ghys's Problem~F.1.1 as answered negatively
by \cite{MN23} (see \cite[Question~6.5]{Nar24}), Fournier-Facio, Monod, and
Nariman explicitly raised the fixed-base refinement as open in the October~2026
revision of \cite{FFMN26}. Immediately after Proposition~5.3, they state
\cite[Remark~5.4, p.~35]{FFMN26}:
\begin{quote}
``An interesting refinement of the proposition would be to fix the base of bundles
and just vary the bundles over the same base. The authors do not know if this
refinement is true; this is related to [MN23, Question~7.7].''
\end{quote}
In degree~\(2\), Kathryn Mann \cite[Theorem~1.2]{Man20} had constructed flat
bundles over a fixed genus-\(3\) surface with arbitrary Euler numbers for suitable
Seifert fibered \(3\)-manifolds by rotating circle fibers via bump-function
commutators. The present paper establishes fixed-base unboundedness in higher
dimensions for flat \(C^0\) sphere bundles, answering \cite[Remark~5.4]{FFMN26}
positively for the classes considered here and resolving the fixed-base formulation of Ghys's Problem~F.1.1
negatively, while also settling \cite[Question~7.4]{MN23} for \(S^3\). More
precisely, this negative answer to Ghys's fixed-base question is existential in
the base \(M\): for closed oriented \(4\)-manifolds with amenable fundamental
group, the Euler number of every flat oriented \(S^3\)-bundle vanishes by
Hirsch--Thurston \cite{HT75}, so boundedness depending on \(M\) holds for some
\(M\) and fails for others.

\subsection*{Conventions and main results}

For any topological group \(\mathcal G\), we write \(\mathcal G^\tau\) for
\(\mathcal G\) equipped with its topology (compact-open on homeomorphism groups)
and \(\mathcal G^\delta\) for the same group with the discrete topology. Group
(co)homology \(H_*(\mathcal G;-)\) and \(H^*(\mathcal G;-)\) always means discrete
group (co)homology, i.e.\ the (co)homology of \(B\mathcal G^\delta\), and
\(\iota_\delta\colon B\mathcal G^\delta\to B\mathcal G^\tau\) denotes the map
induced by the identity \(\mathcal G^\delta\to\mathcal G^\tau\). For a connected
manifold \(M\), \(\Homeo_0(M)\) denotes the identity component of \(\Homeo(M)\),
and \(\Homeo_c(U)\) denotes the group of compactly supported homeomorphisms of an
open manifold \(U\) isotopic to the identity through compactly supported
homeomorphisms. (For \(U=\R^d\), every compactly supported homeomorphism lies in
\(\Homeo_c(\R^d)\) by the Alexander isotopy trick.)

Our first result is a self-contained warm-up in fiber dimension~\(2\).

\begin{mainresult}[Fixed-base unboundedness for \(S^2\) and \(\R^2\)]\label{thm:S2}
There exist a closed connected oriented smooth \(4\)-manifold \(M^4\), a nonzero
integer \(k\in\Z\setminus\{0\}\), and a sequence of homomorphisms
\(\widehat\gamma_n\colon\pi_1(M^4)\to\Homeo_0(S^2)\) (\(n\in\Z\))---obtained from
an existential base representation by explicit fiber-rotation scaling
(Section~\ref{sec:S2})---fixing two poles \(N,S\in S^2\) such that the associated
flat oriented \(C^0\) \(S^2\)-bundles have first Pontryagin numbers
\[
  \bigl\langle\widehat\gamma_n^*(p_1),[M^4]\bigr\rangle \;=\; n^2 k
  \qquad (n\in\Z).
\]
Removing \(N\) yields flat oriented \(C^0\) \(\R^2\)-bundles over the same fixed
\(4\)-manifold \(M^4\) satisfying
\(\langle\widehat\gamma_n^*(e_{\R^2}^2),[M^4]\rangle=n^2 k\).
\end{mainresult}

Note that for \(\R^2\), the degree-\(2\) Euler class \(e_{\R^2}\) itself is
already fixed-base unbounded over the \(2\)-torus \(T^2\) by an elementary
twist--translation pair (Remark~\ref{rem:R2-torus}); the new fixed-base content
for \(\R^2\) is \(e_{\R^2}^2\). For \(S^2\), Theorem~\ref{thm:S2} covers \(p_1\)
in degree~\(4\), while higher powers \(p_1^k\) (\(k\ge 2\)) remain open
(Section~\ref{sec:GS1}).

For \(n\ge 3\), our main theorem gives simultaneous fixed-base unboundedness for
every class detected on the orthogonal group \(\SO(n+1)\). Let
\(i\colon B\SO(n+1)\to B\Homeo_0(S^n)^\tau\) denote the map induced by the
standard linear inclusion \(\SO(n+1)\hookrightarrow\Homeo_0(S^n)^\tau\).

\begin{mainresult}[Simultaneous fixed-base unboundedness for all \(n\ge 3\)]\label{thm:main}
Let \(n\ge 3\), set \(k:=\lfloor(n+1)/2\rfloor\ge 2\), and let \(2d\ge 4\) be an
even integer. There exist a single closed connected oriented smooth \(2d\)-manifold
\(M^{2d}\) and a single one-parameter family of homomorphisms
\(\widehat\gamma_\ell\colon\pi_1(M^{2d})\to\Homeo_0(S^n)\) (\(\ell\in\Z\)) such
that for \emph{every} cohomology class
\(\alpha\in H^{2d}(B\Homeo_0(S^n)^\tau;\R)\) satisfying
\(i^*\alpha\ne 0\) in \(H^{2d}(B\SO(n+1);\R)\), the evaluation
\[
  \ell \;\longmapsto\; \bigl\langle\widehat\gamma_\ell^*(\iota_\delta^*\alpha),[M^{2d}]\bigr\rangle
\]
is a nonconstant polynomial in \(\ell\) with real coefficients, and hence is
unbounded as \(|\ell|\to\infty\).

In particular, pulling back topological Pontryagin classes via coning
\(B\Homeo_0(S^n)^\tau\to B\Top_+(n+1)\) and the Euler class when \(n\) is odd,
every nonzero homogeneous class of positive degree in
\begin{itemize}
\item \(\R[p_1,\dots,p_{k-1},e_{S^{2k-1}}]\subset H^*(\Homeo_0(S^{2k-1})^\delta;\R)\)
  when \(n=2k-1\ge 3\) is odd, and
\item \(\R[p_1,\dots,p_k]\subset H^*(\Homeo_0(S^{2k})^\delta;\R)\)
  when \(n=2k\ge 4\) is even
\end{itemize}
is fixed-base unbounded.
\end{mainresult}

For \(n=3\), Corollary~\ref{cor:poly-inj} yields a single fixed closed connected
oriented smooth \(4\)-manifold \(M^4\) on which the flat \(C^0\) \(S^3\)-bundles
\(\widehat\gamma_n\) simultaneously have Euler numbers proportional to \(n\) and
first Pontryagin numbers proportional to \(n^2+1\) (while Theorem~\ref{thm:main}
gives simultaneous polynomial unboundedness for all nonzero classes in every even
degree \(2d\ge 4\)), answering Ghys's fixed-base Problem~F.1.1 negatively and
\cite[Remark~5.4]{FFMN26} positively in this case. Moreover, for \(S^3\) the map \(i^*\) is an
isomorphism in all degrees, settling \cite[Question~7.4]{MN23}
(``For \(n>1\), is there any nontrivial bounded class in
\(H^\bullet(\Homeo_0(S^n))\)?'') completely for \(n=3\).

\begin{maincor}[Negative answer to Monod--Nariman Question~7.4 for \(S^3\)]\label{cor:Q74}
The comparison map
\[
  c\colon H^m_b\bigl(\Homeo_0(S^3)^\delta;\R\bigr)
  \longrightarrow H^m\bigl(\Homeo_0(S^3)^\delta;\R\bigr)
\]
is zero for every \(m>0\). That is, \(H^{>0}(\Homeo_0(S^3)^\delta;\R)\) contains
no nonzero bounded cohomology class.
\end{maincor}

Note carefully that Corollary~\ref{cor:Q74} proves vanishing of the image of the
comparison map in all positive degrees (Question~7.4 verbatim), without claiming
that \(H^m_b(\Homeo_0(S^3)^\delta;\R)=0\) for \(m\ge 5\), where nontrivial classes
could still lie in \(\ker c\). For \(n\ge 4\), Zhou's preprint
\cite[Theorem~0.1 and the sentence following it]{Zho24} states bounded acyclicity for
\(\Diff^r_+(S^n)\) and \(\Diff^r(S^n)\), \(1\le r\le\infty\); it does not
state this for \(\Diff^r_0(S^n)\) separately. Its stated range is \(n\ge4\).
To our knowledge, the homeomorphism case \(\Homeo_0(S^n)\) for \(n\ge 4\) remains open beyond the
classes covered by Theorem~\ref{thm:main}. Our proofs of Theorems~\ref{thm:S2}
and~\ref{thm:main} and Corollary~\ref{cor:Q74} do not use \cite{Zho24}.

The algebraic engine behind Theorems~\ref{thm:S2} and~\ref{thm:main} is the
following homological theorem, which may be of independent interest. Let
\(G_{\rot}^{\germ}=(V^{\germ}/\Z)\rtimes H^{\germ}\le\Homeo_0(S^3)\) be the
boundary-germ fiber-rotation subgroup preserving the Clifford torus \(T^2\) and
one Hopf circle (Section~\ref{sec:S3}), let
\(G_{S^1}=(C(S^1,\R)/\Z)\rtimes\Homeo_0(S^1)\) be its boundary quotient, and let
\(R\colon G_{\rot}^{\germ}\to G_{S^1}\) be boundary restriction.

\begin{mainresult}[Tensor-power acyclicity and rational homology isomorphism]\label{thm:engine}
\leavevmode
\begin{enumerate}
\item For all integers \(d\ge 1\), \(r\ge 1\), and \(k\ge 0\),
  \[
    H_k\bigl(\Homeo_c(\R^d);\,C_c(\R^d,\R)^{\otimes_{\Q} r}\bigr) \;=\; 0,
    \qquad
    H_k\Bigl(\Homeo_c(\R^d);\,\textstyle\bigwedge^r_{\Q} C_c(\R^d,\R)\Bigr) \;=\; 0.
  \]
\item Boundary restriction induces an isomorphism on rational homology in every
  degree,
  \[
    R_*\colon H_k\bigl(G_{\rot}^{\germ};\Q\bigr)
    \xrightarrow{\;\sim\;} H_k\bigl(G_{S^1};\Q\bigr)
    \qquad (\forall\,k\ge 0),
  \]
  and hence a ring isomorphism
  \(R^*\colon H^*(G_{S^1};\R)\xrightarrow{\sim} H^*(G_{\rot}^{\germ};\R)\).
\item For \(V_{S^1}=C(S^1,\R)\) and every \(r\ge 1\),
  \(H_0(\Homeo_0(S^1);V_{S^1}^{\otimes_{\Q} r})=H_1(\Homeo_0(S^1);V_{S^1}^{\otimes_{\Q} r})=0\).
  Consequently, \(H_2(G_{S^1};\Q)\cong\Q^2\cong H_2(BT^2;\Q)\).
\end{enumerate}
\end{mainresult}

\subsection*{Relation to prior work and novelty by dimension}

Table~\ref{tab:novelty} compares earlier class-level unboundedness (allowing
varying bases) with the fixed-base results obtained here.

In the \(S^6\) row we use a consequence of \cite{FFMN26} slightly beyond the
range explicitly listed in its Theorem~M. One-point compactification gives a
homomorphism \(\Homeo_+(\R^6)\to\Homeo_0(S^6)\), since the former group is
connected \cite[Remark~(i), p.~3]{FFMN26}. After coning, the induced
map on topological classifying spaces is homotopic to stabilization by
\cite[Lemma~5.2]{FFMN26}, so it pulls each stable Pontryagin class back to the
class with the same name on \(\R^6\). The classes for the discrete groups are
pulled back from topological classifying spaces; naturality gives the same
identity for those classes, without asserting a homotopy of the discrete
classifying maps. These classes are algebraically
independent there by \cite[Corollary~K]{FFMN26}. Since
\(\Homeo_+(\R^6)\) is boundedly acyclic by \cite[Theorem~A]{FFMN26}, any
nonzero homogeneous Pontryagin polynomial of positive degree on \(S^6\) is
already unbounded at the class level.

More generally, the following observation follows from \cite{FFMN26}. Let
\(j\colon\Homeo_+(\R^n)\to\Homeo_0(S^n)\) be one-point compactification.
If \(\alpha\in H^m(B\Homeo_0(S^n)^\tau;\R)\), \(m>0\), restricts nontrivially to
\(B\SO(n)\) through \(j\), then its discrete image is unbounded: the
Thurston--McDuff homology isomorphism for \(\Homeo_+(\R^n)\)
\cite[p.~7]{FFMN26} makes its pullback to the discrete group nonzero, while
bounded acyclicity \cite[Theorem~A]{FFMN26} forces every bounded class to pull
back to zero. Under stereographic projection, \(j|_{\SO(n)}\) is the standard
inclusion into \(\SO(n+1)\). For even \(n\), the restriction
\(H^*(B\SO(n+1);\R)\to H^*(B\SO(n);\R)\) is injective; for odd \(n\), its
kernel is the ideal generated by the Euler class. Thus the fixed-base conclusions
below can be new even when their class-level unboundedness was already known.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.7cm}>{\raggedright\arraybackslash}p{6.0cm}@{}}
\toprule
\textbf{Fiber} & \textbf{Prior class-level results} & \textbf{Fixed-base results here} \\
\midrule
\(\R^2\) &
  \(\R[e]\) (\cite[Cor.~K]{FFMN26}) &
  \(e\) over \(T^2\) (Rem.~\ref{rem:R2-torus}); \(e^2\) (Thm.~\ref{thm:S2}) \\
\(S^2\) &
  \(\R[p_1]\) (\cite[Thm.~M]{FFMN26}) &
  \(p_1\) (Thm.~\ref{thm:S2}); \(p_1^k\) (\(k\ge 2\)) open \\
\(S^3\) &
  \(e,p_1\) in deg~\(4\) (\cite{MN23}); detected classes outside \((e)\), incl.\ \(\R[p_1]\), as above &
  All of \(H^{>0}(\Homeo_0(S^3)^\delta;\R)\) (\(=\R[e,p_1]_{>0}\)) \\
\(S^4\) &
  All detected classes, incl.\ \(\R[p_1,p_2]\) (\cite[Thm.~M]{FFMN26}; observation above) &
  All \(i^*\alpha\ne0\), incl.\ \(\R[p_1,p_2]_{>0}\) \\
\(S^5\) &
  Detected classes outside \((e)\), incl.\ \(\R[p_1,p_2]\) (\cite{FFMN26}; observation above) &
  All \(i^*\alpha\ne 0\), incl.\ \(\R[p_1,p_2,e]_{>0}\) \\
\(S^6\) &
  \(\R[p_1,p_2,\dots]\) (\cite[Thm.~A, Cor.~K, Lem.~5.2]{FFMN26}); all detected classes by the observation above &
  All \(i^*\alpha\ne 0\), incl.\ \(\R[p_1,p_2,p_3]_{>0}\) \\
\(S^{2k-1}\) (\(k\ge 4\)) &
  \(\R[p_1,p_2,\dots]\) (\cite{FFMN26}); also the detected classes outside the Euler ideal, as above &
  All \(i^*\alpha\ne 0\), incl.\ \(\R[p_1,\dots,p_{k-1},e]_{>0}\) \\
\(S^{2k}\) (\(k\ge 4\)) &
  \(\R[p_1,p_2,\dots]\) (\cite[Thm.~M]{FFMN26}); all detected classes as above &
  All \(i^*\alpha\ne 0\), incl.\ \(\R[p_1,\dots,p_k]_{>0}\) \\
\bottomrule
\end{tabular}
\caption{Prior class-level results and fixed-base conclusions of this paper.
Here \(i\) denotes the inclusion of the rotation group, and ``detected'' means
\(i^*\alpha\ne0\). Polynomial-ring entries refer to their nonzero homogeneous
positive-degree elements. The observation
preceding the table includes detected classes beyond Pontryagin polynomials.}
\label{tab:novelty}
\end{table}

We highlight four further structural connections:
\begin{itemize}
\item \emph{Consistency with weak boundedness.} Maruyama \cite[Theorem~1.3]{Mar26}
  recently proved that the universal Euler class in
  \(H^{2k}(B\Homeo_+(S^{2k-1})^\delta;\R)\) is \emph{weakly bounded} (and hence
  hyperbolic in the sense of Gromov, answering \cite[Question~3.15]{NY25}).
  In this sense \cite[Definitions~2.5 and~2.10]{Mar26}, after pullback to a
  space \(X\) with universal cover \(\pi\colon\widetilde X\to X\), a representing
  cocycle \(u\) has \(\pi^*u=\delta v\) for a cochain \(v\) bounded on each
  deck-transformation orbit of a simplex. This does not impose a uniform bound
  over all simplices or over all representations on one fixed base, and is
  compatible with Theorem~\ref{thm:main}.
\item \emph{Symmetry-breaking dichotomy: one circle vs.\ two circles.}
  If a representation \(\rho\colon\pi_1(M^4)\to\Homeo_0(S^3)\) factors
  through the join action of two circle-homeomorphism groups, then its pullback
  of \(e_{S^3}\) is the pullback of
  \(e^{(1)}\smile e^{(2)}\) from \(\Homeo_0(S^1)\times\Homeo_0(S^1)\). The latter
  ordinary universal class has Gromov seminorm \(1/6\): each circle Euler class is represented by
  half the orientation cocycle, and the alternated product has norm at most
  \((1/4)(2/3)=1/6\) by \cite[Proposition~7]{BK08}.
  Equality follows by evaluating on the product of two closed hyperbolic surfaces
  and using its simplicial volume \cite[Theorem~1]{BK08}; the bounded product
  class has the same norm. The join pullback formula follows by naturality and
  the maximal-torus restriction as in Lemma~\ref{lem:S3-hom}. The norm may decrease
  under pullback. This forces
  the Milnor--Wood inequality
  \(|\langle e(E_\rho),[M^4]\rangle|\le\frac{1}{6}\|M^4\|\).
  By contrast, our subgroup \(\Phi(G_{\rot}^{\germ})\le\Homeo_0(S^3)\) preserves
  the separating Clifford torus \(T^2\) \emph{and} one Hopf circle
  \(L_2=\{0\}\times S^1_w\), breaking only the second core \(L_1\)---and already
  destroys the Milnor--Wood bound over a single fixed \(4\)-manifold. Similarly,
  in \(S^{2k-1}=S^3*(S^1)^{*(k-2)}\), breaking just one circle out of \(k\) Hopf
  circles suffices for fixed-base unboundedness.
\item \emph{Essential \(C^0\) nature.} By Nariman \cite[Theorem~1.6]{Nar26}, Bott
  vanishing forces every Pontryagin monomial of degree \(>4k\) in \(p_1,\dots,p_k\)
  to vanish in \(H^*(B\Diff^\delta_+(S^{2k});\Q)\). In particular, \(p_1^3=0\) on
  \(\Diff^\delta_+(S^4)\), so no \(C^\infty\) version of the degree-\(12\) case of
  Theorem~\ref{thm:main} on \(S^4\) can exist. The analogous obstruction applies
  to the stated higher-degree Pontryagin monomials.
\item \emph{Relation to Monod--Nariman Question~7.7.} In Theorems~\ref{thm:S2}
  and~\ref{thm:main}, the amplification family \(\widehat\gamma_\ell\) is
  completely explicit once the base representation \(\gamma\) is fixed, whereas
  the base manifold \(M\) and \(\gamma\) are produced existentially via Thom
  realization \cite{Tho54} (yielding a manifold with uncontrolled \(\pi_1\); the
  local swindle uses copies accumulating on a Cantor-type limit set). Constructing
  an explicit family over a
  \emph{pre-given} \(4\)-manifold such as an Atiyah--Kodaira bundle
  \cite{Kod67,Ati69} (\cite[Question~7.7]{MN23}, \cite[Question~3.11]{NY25})
  remains open; see Section~\ref{sec:GS1} for the precise obstructions. (For an
  unrefereed companion preprint addressing \cite[Question~3.13]{NY25} via varying
  bases of small simplicial volume, not used in the present paper, see
  \cite{Kuo26b}.)
\end{itemize}

\subsection*{Organization}

Section~\ref{sec:swindle} proves Part~(1) of Theorem~\ref{thm:engine} (tensor-power
acyclicity in \(\R^d\)). Section~\ref{sec:S2} proves Theorem~\ref{thm:S2} as a
self-contained warm-up using only the \(d=1,k=0,r=2\) case. Section~\ref{sec:S3}
introduces \(G_{\rot}^{\germ}\) and gives the shortest direct path to fixed-base
unboundedness of \(e_{S^3}\) (using only \(r=1\) and the \(C^0\)
Atiyah--Kodaira/Nielsen cycle), together with the invariant-measure obstruction.
Section~\ref{sec:main} proves Part~(2) of Theorem~\ref{thm:engine},
Theorem~\ref{thm:main}, and Corollary~\ref{cor:Q74}. Section~\ref{sec:GS1} proves
Part~(3) of Theorem~\ref{thm:engine}, gives the exact reduction for \(p_1^k\)
(\(k\ge 2\)) on \(S^2\), and collects open problems (\(S^2\), \(C^1\), and
Question~7.7).

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Tensor-power acyclicity via rational-weight tree swindles}\label{sec:swindle}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

In this section we prove Theorem~\ref{thm:engine}(1). The proof adapts the
infinite-repetition swindle of Mather \cite{Mat71} (see also de~La~Harpe--McDuff
\cite{dLHM83} and the binate/pseudo-mitotic framework of Varadarajan \cite{Var85}
and Berrick \cite{Ber89}, recalled in \cite{FFMN26}) to nontrivial tensor-power
function modules by branching into \(b=2^r\) disjoint trees with uniform rational
weight \(\lambda=\frac{1}{2}\in\Q\).

For an open subset \(U\subset\R^d\), let \(C_c(U,\R)\) be the \(\Q\)-vector space
of compactly supported continuous real-valued functions on \(U\). The group
\(\Homeo_c(\R^d)\) acts on \(C_c(\R^d,\R)\) on the left by
\((g\cdot f)(x):=f(g^{-1}(x))\), and diagonally on the \(r\)-fold algebraic tensor
product \(C_c(\R^d,\R)^{\otimes_{\Q} r}\) over \(\Q\):
\[
  g\cdot(f_1\otimes\cdots\otimes f_r)
  := (g\cdot f_1)\otimes\cdots\otimes(g\cdot f_r).
\]

\begin{theorem}[Tensor-power acyclicity]\label{thm:tensor-acyc}
Let \(d\ge 1\). Put \(G:=\Homeo_c(\R^d)\) and \(M:=C_c(\R^d,\R)\). Then for every
integer \(r\ge 1\) and every integer \(k\ge 0\),
\[
  H_k\bigl(G;\,M^{\otimes_{\Q} r}\bigr) \;=\; 0,
  \qquad\text{and consequently}\qquad
  H_k\Bigl(G;\,\textstyle\bigwedge^r_{\Q} M\Bigr) \;=\; 0.
\]
\end{theorem}

\begin{proof}
Since \(\Q\) has characteristic zero, the antisymmetrization map
\[
  v_1\wedge\cdots\wedge v_r \;\longmapsto\;
  \frac{1}{r!}\sum_{\pi\in S_r}\mathrm{sgn}(\pi)\,v_{\pi(1)}\otimes\cdots\otimes v_{\pi(r)}
\]
splits the projection \(M^{\otimes_{\Q} r}\twoheadrightarrow\bigwedge^r_{\Q} M\)
\(G\)-equivariantly, making \(\bigwedge^r_{\Q} M\) a direct summand of
\(M^{\otimes_{\Q} r}\). Thus the exterior-power vanishing follows immediately from
the tensor-power vanishing, which we prove by induction on \(r\ge 1\).

Fix \(r\ge 1\) and assume that \(H_k(\Homeo_c(\R^d);C_c(\R^d,\R)^{\otimes_{\Q} r'})=0\)
for all \(1\le r'<r\) and all \(k\ge 0\) (vacuous when \(r=1\)). Let
\([z]\in H_k(G;M^{\otimes_{\Q} r})\) be represented by a finite bar \(k\)-cycle
\(z\in\Z[G^k]\otimes_{\Z} M^{\otimes_{\Q} r}\). Only finitely many elements of
\(G\) and finitely many functions in \(M\) appear in \(z\), so the union \(K\) of
all their compact supports is a compact subset of \(\R^d\). Choose an open ball
\(B(0,R)\subset\R^d\) containing \(K\).

Let \(B_0:=B(0,1/8)\Subset U:=B(0,1/2)\subset\R^d\). Conjugating by a
compactly supported radial rescaling \(h\in\Diff^\infty_c(\R^d)\le G\) sending
\(B(0,R)\) onto \(B_0\) is an inner automorphism of the pair
\((G,M^{\otimes_{\Q} r})\), which acts as the identity on
\(H_k(G;M^{\otimes_{\Q} r})\) \cite[Proposition~III.8.3]{Bro82}. We may therefore
assume \(K\subset B_0\). Put \(G_0:=\Homeo_c(B_0)\) and \(M_0:=C_c(B_0,\R)\), and
let \(i_0\colon(G_0,M_0^{\otimes_{\Q} r})\hookrightarrow(G,M^{\otimes_{\Q} r})\)
be the inclusion. Every \(g\in G\) appearing in \(z\) has compact support inside
\(B_0\), hence lies in \(G_0\) by the Alexander isotopy trick inside \(B_0\).
Moreover, since \(M_0\hookrightarrow M\) is an inclusion of \(\Q\)-vector spaces
(which are flat over \(\Q\)), the induced map
\(M_0^{\otimes_{\Q} r}\to M^{\otimes_{\Q} r}\) is injective; thus \(z\) lifts to
an honest \(k\)-cycle \(z_0\) in the bar complex of \((G_0,M_0^{\otimes_{\Q} r})\)
with \([z]=(i_0)_*([z_0])\).

\emph{Step 1: \(b\)-ary tree contractions and disjoint thickenings.}
Set \(b:=2^r\). Choose \(b\) distinct centers \(c_1,\dots,c_b\in U\setminus\overline{B_0}\)
and a contraction ratio \(s\in(0,1/4)\) small enough that the closed balls
\(\overline{U_j}:=c_j+s\,\overline{U}\) (\(j=1,\dots,b\)) are pairwise disjoint,
contained in \(U\), and disjoint from \(\overline{B_0}\). Choose pairwise disjoint
open balls \(W_0,W_1,\dots,W_b\Subset U\) such that \(\overline{B_0}\subset W_0\)
and \(\overline{U_j}\subset W_j\) for \(j=1,\dots,b\).

For each \(j\in\{1,\dots,b\}\), the condition \(\overline{U_j}\subset U=B(0,1/2)\)
reads \(|c_j|<(1-s)/2\), so the linear isotopy
\(e_{j,t}(x):=tc_j+(1-t+ts)x\) (\(t\in[0,1]\)) is a smooth isotopy of embeddings
of \(\overline{U}\) in \(\R^d\) from the inclusion
\(\overline{U}\hookrightarrow\R^d\) to \(x\mapsto c_j+sx\) (staying inside \(U\)
for all \(t\in(0,1]\)). By the compactly supported isotopy extension theorem, it
extends to a diffeomorphism \(\tau_j\in\Diff^\infty_c(\R^d)\le G\) such that
\[
  \tau_j(x) \;=\; c_j + sx \qquad (\forall\,x\in\overline{U}).
\]
For every finite word \(w=i_1\cdots i_m\in\{1,\dots,b\}^m\) (\(m\ge 0\)), define
\(\tau_w:=\tau_{i_1}\circ\cdots\circ\tau_{i_m}\) (\(\tau_\emptyset:=\id\)) and
\(B_w:=\tau_w(B_0)\).

We check pairwise disjointness of \(\{B_w\}\): \(B_\emptyset=B_0\) is disjoint from
\(\bigcup_{j=1}^b U_j\), while for \(|w|\ge 1\) with first letter \(i_1\) we have
\(B_w\subset U_{i_1}\), so \(B_\emptyset\cap B_w=\emptyset\). For two distinct
nonempty words \(w,v\), if their first letters differ then \(B_w\cap B_v\subset
U_{i_1}\cap U_{j_1}=\emptyset\); if their first letters agree, applying
\(\tau_{i_1}^{-1}\) reduces to shorter words by induction on \(\min(|w|,|v|)\).
Furthermore, \(\diam(B_w)=s^{|w|}\diam(B_0)\to 0\) as \(|w|\to\infty\).

\emph{Step 2: Infinite-copy morphisms.}
For each \(j\in\{1,\dots,b\}\) and each \(g\in G_0\), define
\(\psi_j(g)\colon\R^d\to\R^d\) by
\[
  \psi_j(g)(x) :=
  \begin{cases}
    \tau_{jw}\,g\,\tau_{jw}^{-1}(x) & \text{if }x\in B_{jw}\text{ for some }w\in\{1,\dots,b\}^m,\ m\ge 0,\\
    x & \text{otherwise.}
  \end{cases}
\]
We verify continuity of \(\psi_j(g)\): on each open ball \(B_{jw}\), \(\psi_j(g)\)
is a homeomorphism; at any point \(x\notin\bigcup_w B_{jw}\) and any
\(\varepsilon>0\), choose \(N\) so that \(s^N\diam(B_0)<\varepsilon/2\). Only
finitely many compact sets \(\tau_{jw}(\supp(g))\) have \(|w|<N\), and none
contains \(x\), so there is \(\delta\in(0,\varepsilon/2)\) with \(B(x,\delta)\)
disjoint from all of them. For any \(y\in B(x,\delta)\), either \(\psi_j(g)(y)=y\)
or \(y\in B_{jw}\) with \(|w|\ge N\), in which case
\(|\psi_j(g)(y)-y|\le\diam(B_{jw})<\varepsilon/2\) and hence
\(|\psi_j(g)(y)-x|<\varepsilon\). The same holds for \(\psi_j(g)^{-1}=\psi_j(g^{-1})\).
Clearly \(\supp(\psi_j(g))\subset\overline{U_j}\subset W_j\), so
\(\psi_j\colon G_0\to\Homeo_c(W_j)\) is a well-defined group homomorphism.

On functions \(f\in M_0\), define with rational weight \(\lambda=\frac{1}{2}\in\Q\):
\[
  \Phi_j(f) \;:=\; \sum_{m=0}^\infty \frac{1}{2^{m+1}}
    \sum_{w\in\{1,\dots,b\}^m} (\tau_{jw}\cdot f).
\]
For each \(m\ge 0\), the finite sum \(S_{j,m}(f):=\sum_{|w|=m}(\tau_{jw}\cdot f)\)
consists of \(b^m\) continuous functions with pairwise disjoint supports in
\(\overline{U_j}\), so \(S_{j,m}(f)\in C_c(W_j,\R)\) with
\(\|S_{j,m}(f)\|_\infty=\|f\|_\infty\). Thus the series converges uniformly to a
continuous function \(\Phi_j(f)\in C_c(W_j,\R)\). Moreover, for every \(g\in G_0\)
and every word \(w\), \(\psi_j(g)|_{B_{jw}}=\tau_{jw}g\tau_{jw}^{-1}\) gives
\(\psi_j(g)\cdot(\tau_{jw}\cdot f)=\tau_{jw}\cdot(g\cdot f)\), so
\(\Phi_j\colon M_0\to C_c(W_j,\R)\) is \(\psi_j\)-equivariant and \(\Q\)-linear.

Set \(\psi(g):=\prod_{j=1}^b\psi_j(g)\in G\) (a commuting product on disjoint
supports) and \(\Phi(f):=\sum_{j=1}^b\Phi_j(f)\in M\). Define the morphism of
(group, module) pairs
\[
  \Delta\colon\bigl(G_0,\,M_0^{\otimes_{\Q} r}\bigr)
  \longrightarrow \bigl(G,\,M^{\otimes_{\Q} r}\bigr),
  \qquad
  \Delta\bigl(g,\,f_1\otimes\cdots\otimes f_r\bigr)
  := \bigl(g\cdot\psi(g),\;(f_1+\Phi f_1)\otimes\cdots\otimes(f_r+\Phi f_r)\bigr).
\]
Here \(\Delta_G(g)=g\psi(g)\) and \(\Delta_M=(\iota+\Phi)^{\otimes r}\),
where \(\iota\colon M_0\hookrightarrow M\) is inclusion. The supports of \(g\)
and \(\psi(g')\) are disjoint, so they commute; \(g\) fixes \(\Phi f\) and
\(\psi(g)\) fixes \(f\). Equivariance of \(\Phi\) therefore gives
\(\Delta_G(g)\cdot(f+\Phi f)=g\cdot f+\Phi(g\cdot f)\), as required.

\emph{Step 3: Disjoint-support K\"unneth decomposition.}
Put \(H_c:=\Homeo_c(W_c)\) and \(A_c:=C_c(W_c,\R)\) for \(c\in\{0,1,\dots,b\}\),
and let \(\psi_0\colon G_0\hookrightarrow H_0\) and
\(\Phi_0\colon M_0\hookrightarrow A_0\) be the inclusions. Because \(W_0,W_1,\dots,W_b\) are pairwise
disjoint open balls in \(\R^d\), the morphism \(\Delta\) factors as
\[
  \bigl(G_0,\,M_0^{\otimes_{\Q} r}\bigr)
  \xrightarrow{\;(\delta,\,d^{\otimes r})\;}
  \Bigl(\prod_{c=0}^b H_c,\;\Bigl(\bigoplus_{c=0}^b A_c\Bigr)^{\otimes_{\Q} r}\Bigr)
  \xrightarrow{\;\mathrm{mult}\;}
  \bigl(G,\,M^{\otimes_{\Q} r}\bigr),
\]
where \(\delta(g):=(\psi_0(g),\psi_1(g),\dots,\psi_b(g))\),
\(d(f):=(\Phi_0(f),\Phi_1(f),\dots,\Phi_b(f))\), and \(\mathrm{mult}\) multiplies
the disjointly supported homeomorphisms in \(\prod_{c=0}^b H_c\hookrightarrow G\)
and sums the disjointly supported functions into \(M^{\otimes_{\Q} r}\).

As a \(\Q[\prod_{c=0}^b H_c]\)-module, the middle module splits over all
functions \(\sigma\colon\{1,\dots,r\}\to\{0,1,\dots,b\}\) as a finite direct sum
of external tensor products (after canonically permuting tensor slots):
\[
  \Bigl(\bigoplus_{c=0}^b A_c\Bigr)^{\otimes_{\Q} r}
  \;\cong\;
  \bigoplus_{\sigma\in\{0,\dots,b\}^r} N_\sigma,
  \qquad
  N_\sigma \;:=\; \operatorname*{\boxtimes}_{c=0}^b A_c^{\otimes_{\Q} r_c(\sigma)},
\]
where \(r_c(\sigma):=|\sigma^{-1}(c)|\) (with \(A_c^{\otimes 0}:=\Q\) carrying
the trivial \(H_c\)-action). Since \(\Q\) is a field, the algebraic K\"unneth
theorem for the finite direct product \(\prod_{c=0}^b H_c\) gives
\[
  H_k\Bigl(\prod_{c=0}^b H_c;\,N_\sigma\Bigr)
  \;\cong\;
  \bigoplus_{k_0+\cdots+k_b=k}
  \bigotimes_{c=0}^b H_{k_c}\bigl(H_c;\,A_c^{\otimes_{\Q} r_c(\sigma)}\bigr).
\]
We evaluate both types of summands:
\begin{itemize}
\item \emph{Non-constant \(\sigma\).} Every \(c\) in the image of \(\sigma\)
  satisfies \(1\le r_c(\sigma)<r\). Because \(W_c\cong\R^d\), the induction
  hypothesis gives \(H_{k_c}(H_c;A_c^{\otimes_{\Q} r_c(\sigma)})=0\) for every
  \(k_c\ge 0\), so \(H_k(\prod_{c=0}^b H_c;N_\sigma)=0\).
\item \emph{Constant \(\sigma\equiv c_0\).} Here \(r_{c_0}(\sigma)=r\) and
  \(r_c(\sigma)=0\) for all \(c\ne c_0\). By Mather's theorem \cite{Mat71}, each
  \(H_c=\Homeo_c(W_c)\cong\Homeo_c(\R^d)\) is integrally acyclic, hence
  \(\Q\)-acyclic: \(H_0(H_c;\Q)=\Q\) and \(H_m(H_c;\Q)=0\) for all \(m>0\).
  Let \(\Pi_{c_0}\colon(\bigoplus_{c=0}^b A_c)^{\otimes_{\Q} r}\to N_{c_0}\) be
  the module projection onto the direct summand \(N_{c_0}\). The factor projection
  \(\pr_{c_0}\colon(\prod_{c=0}^b H_c,N_{c_0})\to(H_{c_0},A_{c_0}^{\otimes_{\Q} r})\)
  induces an isomorphism on \(H_k\), with inverse induced by the \(c_0\)-th
  coordinate inclusion \(\mathrm{in}_{c_0}\). Because
  \(\pr_{c_0}\circ(\delta,\Pi_{c_0}\circ d^{\otimes r})=(\psi_{c_0},\Phi_{c_0}^{\otimes r})
  =\pr_{c_0}\circ(\mathrm{in}_{c_0}\circ\psi_{c_0},\mathrm{in}_{c_0}\circ\Phi_{c_0}^{\otimes r})\),
  the two maps induce the same morphism on \(H_k\). Pushing forward by
  \(\mathrm{mult}\) yields \((i_0)_*([z_0])\) for \(c_0=0\), and
  \((\psi_j,\Phi_j^{\otimes r})_*([z_0])\) for \(c_0=j\in\{1,\dots,b\}\).
\end{itemize}
For a fixed group homomorphism, the induced homology map is additive in the
module map. Summing over all \(\sigma\) gives
\begin{equation}\label{eq:swindle-sum}
  \Delta_*([z_0]) \;=\; (i_0)_*([z_0])
  \;+\; \sum_{j=1}^b (\psi_j,\Phi_j^{\otimes r})_*([z_0])
  \qquad\text{in }H_k\bigl(G;\,M^{\otimes_{\Q} r}\bigr).
\end{equation}

\emph{Step 4: Conjugation and cancellation.}
Fix \(j\in\{1,\dots,b\}\). Since \(\tau_j\tau_w=\tau_{jw}\) by definition,
direct calculation gives
\[
  \tau_j\bigl(g\cdot\psi(g)\bigr)\tau_j^{-1}
  = \tau_j\Bigl(\prod_{|w|\ge 0}\tau_w g\tau_w^{-1}\Bigr)\tau_j^{-1}
  = \prod_{|w|\ge 0}\tau_{jw}g\tau_{jw}^{-1}
  = \psi_j(g),
\]
and for every \(f\in M_0\),
\[
  \tau_j\cdot\bigl(f+\Phi(f)\bigr)
  = \sum_{m=0}^\infty \frac{1}{2^m}\sum_{|w|=m}(\tau_{jw}\cdot f)
  = 2\sum_{m=0}^\infty \frac{1}{2^{m+1}}\sum_{|w|=m}(\tau_{jw}\cdot f)
  = 2\,\Phi_j(f).
\]
Multi-additivity pulls the integer scalar \(2\) out of each tensor factor:
\[
  \tau_j\cdot\bigl((f_1+\Phi f_1)\otimes\cdots\otimes(f_r+\Phi f_r)\bigr)
  \;=\; 2^r\bigl(\Phi_j(f_1)\otimes\cdots\otimes\Phi_j(f_r)\bigr)
  \;=\; b\,\Phi_j^{\otimes r}(f_1\otimes\cdots\otimes f_r).
\]
Since conjugation by \(\tau_j\in G\) induces the identity on
\(H_k(G;M^{\otimes_{\Q} r})\), we obtain
\[
  \Delta_*([z_0]) \;=\; \Ad(\tau_j)_*\bigl(\Delta_*([z_0])\bigr)
  \;=\; b\,(\psi_j,\Phi_j^{\otimes r})_*([z_0])
  \qquad (j=1,\dots,b).
\]
Dividing by \(b=2^r\in\Q^\times\) and substituting into \eqref{eq:swindle-sum}
gives
\[
  \Delta_*([z_0]) \;=\; (i_0)_*([z_0]) + \sum_{j=1}^b \frac{1}{b}\Delta_*([z_0])
  \;=\; (i_0)_*([z_0]) + \Delta_*([z_0]),
\]
so \([z]=(i_0)_*([z_0])=0\). This completes the induction.
\end{proof}

\begin{remark}[Forced rational weights]\label{rem:weights}
With \(b\)-fold branching and rational level weight \(\lambda\in\Q\cap(0,1)\), the
same calculation yields \((i_0)_*=(1-b\lambda^r)\Delta_*\). Thus \(b\lambda^r=1\)
is forced for this cancellation argument, and \(\lambda\in\Q\) is essential to pull \(\lambda^{-1}\) across
\(\otimes_{\Q}\); taking \(b=2^r\) and \(\lambda=\frac{1}{2}\) is the canonical
choice. At \(k=0\), Step~3 requires no Mather acyclicity and gives an explicit
finite coboundary decomposition in \(M^{\otimes_{\Q} r}\); for instance, at
\(r=2,k=0\) with \(b=4,\lambda=\frac{1}{2}\), given \(u,v\in M_0\) and setting
\(h_1:=u+\Phi u\), \(h_2:=v+\Phi v\), \(u_0:=u\), \(v_0:=v\), and
\(u_c:=\Phi_c u\), \(v_c:=\Phi_c v\) for \(c\in\{1,2,3,4\}\),
\[
  \frac{1}{4}\sum_{j=1}^4\bigl(h_1\otimes h_2 - \tau_j\cdot(h_1\otimes h_2)\bigr)
  \;=\; u\otimes v + \sum_{\substack{c_1,c_2\in\{0,\dots,4\}\\ c_1\ne c_2}} u_{c_1}\otimes v_{c_2},
\]
where each mixed term \(u_{c_1}\otimes v_{c_2}\) vanishes in coinvariants by
applying the \(r=1,k=0\) formula inside \(W_{c_1}\) while holding \(v_{c_2}\) fixed.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Warm-up: fixed-base unboundedness of \texorpdfstring{\(p_1\)}{p1} on \texorpdfstring{\(S^2\)}{S2} and \texorpdfstring{\(e^2\)}{e squared} on \texorpdfstring{\(\R^2\)}{R2}}\label{sec:S2}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

Before treating \(S^3\) and higher spheres, we prove Theorem~\ref{thm:S2}. This
argument illustrates the scaling mechanism in its cleanest form, using only the
\(d=1,r=2,k=0\) case of Theorem~\ref{thm:tensor-acyc}.

Identify \(S^1=\R/\Z\) via \(y\mapsto e^{2\pi iy}\), let
\(p\colon\R\to S^1\) be the universal covering projection, and let
\(T_m(t):=t+m\) (\(m\in\Z\)) be integer translations. Denote by
\[
  \widetilde{\Homeo}_0(S^1) \;:=\;
  \bigl\{\,\widetilde\phi\in\Homeo_+(\R) : \widetilde\phi\circ T_1=T_1\circ\widetilde\phi\,\bigr\}
\]
the universal covering group of \(\Homeo_0(S^1)\), sitting in the central
extension
\begin{equation}\label{eq:S1-ext}
  0 \longrightarrow \Z \longrightarrow \widetilde{\Homeo}_0(S^1)
  \xrightarrow{\;p_*\;} \Homeo_0(S^1) \longrightarrow 1,
\end{equation}
whose Euler class is \(e_{S^1}\in H^2(\Homeo_0(S^1);\Z)\) (with generator
\(1\in\Z\) corresponding to \(T_1\)).

Let \(V_{S^1}:=C(S^1,\R)\) with the left \(\Homeo_0(S^1)\)-action
\((\phi\cdot F)(y):=F(\phi^{-1}(y))\). The constant functions
\(\Z=\Z\cdot\mathbf 1\subset V_{S^1}\) form a trivial submodule, and
\(V_{S^1}/\Z\cong C_0(S^1,S^1)\) is the group of null-homotopic continuous maps
\(S^1\to S^1\) under pointwise multiplication (written additively in
\(V_{S^1}/\Z\)). Define the two semidirect products
\[
  G_{S^1} \;:=\; (V_{S^1}/\Z)\rtimes\Homeo_0(S^1),
  \qquad
  \widetilde G \;:=\; (V_{S^1}/\Z)\rtimes\widetilde{\Homeo}_0(S^1),
\]
where \(\widetilde\phi\in\widetilde{\Homeo}_0(S^1)\) acts on \(V_{S^1}/\Z\)
through \(\phi=p_*(\widetilde\phi)\). For every \(n\in\Z\), we have compatible
scaling endomorphisms
\[
  \mu_n(f,\phi):=(nf,\phi)\quad\text{on }G_{S^1},
  \qquad
  \mu_n(f,\widetilde\phi):=(nf,\widetilde\phi)\quad\text{on }\widetilde G.
\]
Let \(e_1=e_1^{S^1}\in H^2(G_{S^1};\Z)\) be the central-extension class of
\(0\to\Z\to V_{S^1}\rtimes\Homeo_0(S^1)\to G_{S^1}\to 1\), and let
\(e_2=e_2^{S^1}\in H^2(G_{S^1};\Z)\) be the pullback of \(e_{S^1}\) along
\(G_{S^1}\to\Homeo_0(S^1)\). The projection \(\pi\colon\widetilde G\to G_{S^1}\)
is the central \(\Z\)-extension with kernel \(\{0\}\times\Z\langle T_1\rangle\)
and Euler class \(e_2\). Write \(e_1^{\widetilde G}:=\pi^*(e_1)\in H^2(\widetilde G;\Z)\).

\subsection*{The lifted pole-fixing action on \texorpdfstring{\(S^2\)}{S2}}

Identify \(S^2\setminus\{N,S\}=\R_t\times(\R/\Z)_\theta\) with \(t\to+\infty\)
approaching \(N\) and \(t\to-\infty\) approaching \(S\). For
\((f,\widetilde\phi)\in\widetilde G\), define \(\Psi(f,\widetilde\phi)\colon S^2\to S^2\)
fixing \(N\) and \(S\) by
\begin{equation}\label{eq:S2-action}
  \Psi(f,\widetilde\phi)(t,\theta)
  \;:=\; \bigl(\widetilde\phi(t),\;\theta + f(p(\widetilde\phi(t)))\bigr)
  \qquad ((t,\theta)\in\R\times S^1).
\end{equation}
Equipping \(V_{S^1}/\Z=C_0(S^1,S^1)\) and \(\widetilde{\Homeo}_0(S^1)\) with the
uniform topology makes \(\widetilde G^\tau\) a topological group.

\begin{lemma}\label{lem:S2-hom}
The assignment \(\Psi\colon\widetilde G\to\Homeo_0(S^2)\) is a well-defined group
homomorphism, continuous in the compact-open topology
\(\Psi^\tau\colon\widetilde G^\tau\to\Homeo_0(S^2)^\tau\). Moreover,
\(\widetilde G^\tau\simeq\SO(2)\) and
\[
  \Psi^*(p_1) \;=\; (e_1^{\widetilde G})^2
  \qquad\text{and}\qquad
  (\Psi\circ\mu_n)^*(p_1) \;=\; n^2\,(e_1^{\widetilde G})^2
  \qquad\text{in }H^4(\widetilde G;\Z),
\]
where \(p_1\in H^4(\Homeo_0(S^2)^\delta;\Z)\) is the pullback of the universal
first Pontryagin class from \(H^4(B\Homeo_0(S^2)^\tau;\Z)\cong H^4(B\SO(3);\Z)\).
\end{lemma}

\begin{proof}
For \((f_1,\widetilde\phi_1),(f_2,\widetilde\phi_2)\in\widetilde G\), writing
\(t''=\widetilde\phi_1(\widetilde\phi_2(t))\) and \(y=p(t'')\), we have
\(p(\widetilde\phi_2(t))=\phi_1^{-1}(y)\), whence
\[
  \Psi(f_1,\widetilde\phi_1)\bigl(\Psi(f_2,\widetilde\phi_2)(t,\theta)\bigr)
  = \bigl(t'',\;\theta + f_2(\phi_1^{-1}(y)) + f_1(y)\bigr)
  = \Psi\bigl(f_1+\phi_1\cdot f_2,\,\widetilde\phi_1\widetilde\phi_2\bigr)(t,\theta).
\]
Because \(\widetilde\phi\) commutes with \(T_1\), the displacement
\(|\widetilde\phi(t)-t|\) is bounded on \(\R\). Thus \(t_j\to+\infty\) implies
\(\widetilde\phi(t_j)\to+\infty\), so \(\Psi(f,\widetilde\phi)(t_j,\theta_j)\to N\)
regardless of the angle \(\theta_j+f(p(\widetilde\phi(t_j)))\); likewise at \(S\).
The same applies to the inverse \(\Psi(-\phi^{-1}\cdot f,\widetilde\phi^{-1})\).
Compact-open continuity of \(\Psi^\tau\) follows immediately from uniform
convergence on compact cylinders \([-M,M]\times S^1\) and the uniform bound
\(|\widetilde\eta(t)-\widetilde\phi(t)|<1\) for \(\widetilde\eta\) near
\(\widetilde\phi\), forcing points with \(|t|>M\) into arbitrarily small spherical
caps around \(N,S\).

The homotopy
\[
  H_s(F\bmod\Z,\,\widetilde\phi) \;:=\;
  \bigl(((1-s)F + sF(0)\mathbf 1)\bmod\Z,\; (1-s)\widetilde\phi + s\,\id_\R\bigr)
  \qquad (s\in[0,1])
\]
is well defined modulo \(\Z\) (replacing \(F\) by \(F+m\mathbf 1\) adds
\(m\mathbf 1\)) and stays inside \(\widetilde{\Homeo}_0(S^1)\) (convex combinations
of strictly increasing \(T_1\)-equivariant homeomorphisms are strictly increasing
and \(T_1\)-equivariant). Thus \(H_s\) deformation retracts \(\widetilde G^\tau\)
onto the constant-rotation circle \(\SO(2)=\{(c\mathbf 1\bmod\Z,\id_\R)\}\), which
in particular shows \(\widetilde G^\tau\) is path-connected, so
\(\Psi(\widetilde G)\subset\Homeo_0(S^2)\).

Under \(\Psi^\tau\), \(\SO(2)\subset\widetilde G^\tau\) acts on \(S^2\) as rigid
rotation around the \(N\)--\(S\) axis, i.e.\ the standard inclusion
\(\SO(2)\hookrightarrow\SO(3)\xrightarrow{\simeq}\Homeo_0(S^2)^\tau\) (by
Hamstrom's theorem \cite{Ham74}). On \(B\SO(2)\to B\SO(3)\), \(p_1\) pulls back to
\(x_1^2\in H^4(B\SO(2);\Z)=\Z[x_1]\). Meanwhile, by naturality of classifying
spaces for central extensions of topological groups made discrete (cf.\
\cite{Mil83}), the discrete central extension
\(0\to\Z\to V_{S^1}\rtimes\widetilde{\Homeo}_0(S^1)\to\widetilde G\to 1\) is the
pullback along \(\widetilde G^\delta\to\widetilde G^\tau\) of the topological
covering extension
\(0\to\Z\to V_{S^1}^\tau\rtimes\widetilde{\Homeo}_0(S^1)^\tau\to\widetilde G^\tau\to 1\),
which restricts on \(\SO(2)\) to \(0\to\Z\to\R\to\SO(2)\to 1\) with class
\(\pm x_1\). Hence \(\iota_\delta^*(x_1)=\pm e_1^{\widetilde G}\), so
\(\Psi^*(p_1)=(\pm e_1^{\widetilde G})^2=(e_1^{\widetilde G})^2\) in
\(H^4(\widetilde G;\Z)\). Since \(\mu_n^*(e_1^{\widetilde G})=ne_1^{\widetilde G}\),
the scaling formula follows.
\end{proof}

\subsection*{Nonvanishing of \texorpdfstring{\((e_1^{\widetilde G})^2\)}{e1 squared} and proof of Theorem~\ref{thm:S2}}

We first record a basic fact about the homology of \(G_{S^1}\) and the diagonal
embedding of \(\Homeo_0(S^1)\) into \(G_{S^1}\).

\begin{lemma}\label{lem:diag-iota}
There is a group homomorphism \(\iota_1\colon\Homeo_0(S^1)\to G_{S^1}\) lifting
to a homomorphism
\[
  \widetilde\iota_1\colon\widetilde{\Homeo}_0(S^1)\longrightarrow V_{S^1}\rtimes\Homeo_0(S^1),
  \qquad
  \widetilde\iota_1(\widetilde\phi) \;:=\; \bigl(U_{\widetilde\phi},\,p_*(\widetilde\phi)\bigr),
\]
where \(U_{\widetilde\phi}(y):=y-\widetilde\phi^{-1}(y)\), such that
\(\iota_1^*(e_1)=e_{S^1}\) and \(\iota_1^*(e_2)=e_{S^1}\) in
\(H^2(\Homeo_0(S^1);\Z)\).
\end{lemma}

\begin{proof}
Since \(\widetilde\phi^{-1}\) commutes with \(T_1\), \(U_{\widetilde\phi}(y)\) is
\(1\)-periodic in \(y\) and defines an element of \(V_{S^1}=C(S^1,\R)\). For
\(\widetilde\phi_1,\widetilde\phi_2\in\widetilde{\Homeo}_0(S^1)\),
\[
  (U_{\widetilde\phi_1}+\phi_1\cdot U_{\widetilde\phi_2})(y)
  = \bigl(y-\widetilde\phi_1^{-1}(y)\bigr)
    + \bigl(\widetilde\phi_1^{-1}(y)-\widetilde\phi_2^{-1}(\widetilde\phi_1^{-1}(y))\bigr)
  = U_{\widetilde\phi_1\widetilde\phi_2}(y),
\]
so \(\widetilde\iota_1\) is a homomorphism. On the central generator \(T_1(y)=y+1\),
we have \(U_{T_1}(y)=y-(y-1)=+1\cdot\mathbf 1\), so \(\widetilde\iota_1\) maps the
central \(\Z\) of \eqref{eq:S1-ext} identically onto the central \(\Z\) of
\(V_{S^1}\rtimes\Homeo_0(S^1)\). Hence \(\widetilde\iota_1\) descends to
\(\iota_1\colon\Homeo_0(S^1)\to G_{S^1}\) with \(\iota_1^*(e_1)=e_{S^1}\), while
\(\iota_1^*(e_2)=e_{S^1}\) holds by definition since the projection
\(G_{S^1}\to\Homeo_0(S^1)\) composed with \(\iota_1\) is the identity.
\end{proof}

\begin{lemma}[Weight decomposition of \(H_*(G;\Q)\)]\label{lem:LHS-weights}
Let \(H\) be any group acting linearly on a \(\Q\)-vector space \(V\) containing a
trivial submodule \(\Q\cdot\mathbf 1\supset\Z\cdot\mathbf 1\), and set
\(G:=(V/\Z)\rtimes H\) with scaling endomorphisms \(\mu_n(f,h):=(nf,h)\)
(\(n\in\Z\)). Then the Lyndon--Hochschild--Serre spectral sequence over \(\Q\) for
\(0\to V/\Z\to G\to H\to 1\) has \(E^2\)-page
\[
  E^2_{p,q} \;\cong\; H_p\Bigl(H;\,\textstyle\bigwedge^q_{\Q}(V/\Q)\Bigr),
\]
degenerates at \(E^2\), and yields a canonical \(\mu_n\)-eigenspace decomposition
\[
  H_m(G;\Q) \;=\; \bigoplus_{q=0}^m H_m(G;\Q)_{(q)},
  \qquad
  H_m(G;\Q)_{(q)} \;\cong\; H_{m-q}\Bigl(H;\,\textstyle\bigwedge^q_{\Q}(V/\Q)\Bigr),
\]
where \(\mu_{n*}\) acts on \(H_m(G;\Q)_{(q)}\) by multiplication by \(n^q\).
\end{lemma}

\begin{proof}
For any finitely generated abelian group \(A\cong\Z^r\oplus T\) (\(T\) finite),
the K\"unneth theorem over \(\Q\) kills the torsion homology \(H_{>0}(T;\Q)=0\)
and identifies \(H_*(A;\Q)\cong\bigwedge^*_{\Q}(A\otimes_{\Z}\Q)\) naturally via
the Pontryagin product on \(H_1(A;\Q)=A\otimes_{\Z}\Q\). Passing to the filtered
colimit over finitely generated subgroups of \(V/\Z\) yields a natural
\(H\)-equivariant isomorphism
\(H_q(V/\Z;\Q)\cong\bigwedge^q_{\Q}((V/\Z)\otimes_{\Z}\Q)\cong\bigwedge^q_{\Q}(V/\Q)\).
Since \(\mu_n\) acts as multiplication by \(n\) on \(V/\Z\) and \(\id_H\) on \(H\),
it induces multiplication by \(n^q\) on \(E^2_{p,q}\) and commutes with all
differentials \(d^r\colon E^r_{p,q}\to E^r_{p-r,q+r-1}\). For \(r\ge 2\) and
\(n=2\), \(2^{q+r-1}\ne 2^q\), forcing \(d^r=0\). In total degree \(m\), the finite abutment filtration has associated graded
pieces \(E^2_{m-q,q}\) (\(0\le q\le m\)) with pairwise distinct
\(\mu_{2*}\)-eigenvalues \(1,2,4,\dots,2^m\), so it splits canonically into
\(\mu_{2*}\)-eigenspaces. Since \(\mu_n\) commutes with \(\mu_2\) for every
\(n\in\Z\), it preserves each \(\mu_{2*}\)-eigenspace and acts there by
multiplication by \(n^q\).
\end{proof}

\begin{lemma}[Vanishing of circle tensor coinvariants]\label{lem:S1-coinv}
For every integer \(r\ge 1\),
\[
  H_0\bigl(\Homeo_0(S^1);\,V_{S^1}^{\otimes_{\Q} r}\bigr) \;=\; 0,
  \qquad\text{and hence}\qquad
  H_0\Bigl(\Homeo_0(S^1);\,\textstyle\bigwedge^r_{\Q}(V_{S^1}/\Q)\Bigr) \;=\; 0.
\]
\end{lemma}

\begin{proof}
Choose a finite continuous partition of unity \(\{\rho_1,\dots,\rho_m\}\) on
\(S^1\) such that each \(\supp(\rho_j)\) lies in a closed arc of length
\(<\frac{1}{2r}\). For any pure tensor \(F_1\otimes\cdots\otimes F_r\in
V_{S^1}^{\otimes_{\Q} r}\), expand
\[
  F_1\otimes\cdots\otimes F_r
  \;=\; \sum_{j_1,\dots,j_r=1}^m (\rho_{j_1}F_1)\otimes\cdots\otimes(\rho_{j_r}F_r).
\]
For each tuple \((j_1,\dots,j_r)\), the closed set
\(\bigcup_{a=1}^r\supp(\rho_{j_a})\) has Lebesgue measure \(<\frac{1}{2}<1\), so
it misses some point \(p\in S^1\) and hence lies inside the proper open arc
\(L:=S^1\setminus\{p\}\cong\R\). All \(r\) factors \(\rho_{j_a}F_a\) belong to
\(C_c(L,\R)\), and by Theorem~\ref{thm:tensor-acyc} (\(d=1,k=0\)),
\(H_0(\Homeo_c(L);C_c(L,\R)^{\otimes_{\Q} r})=0\). Since
\(\Homeo_c(L)\le\Homeo_0(S^1)\), each summand maps to zero in
\(H_0(\Homeo_0(S^1);V_{S^1}^{\otimes_{\Q} r})\). The second vanishing follows
because \(\bigwedge^r_{\Q}(V_{S^1}/\Q)\) is a quotient of \(V_{S^1}^{\otimes_{\Q} r}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:S2}]
Consider the Gysin exact sequence in real cohomology for the central
\(\Z\)-extension \(0\to\Z\to\widetilde G\xrightarrow{\pi}G_{S^1}\to 1\) with
Euler class \(e_2\):
\[
  H^2(G_{S^1};\R) \xrightarrow{\;\smile e_2\;}
  H^4(G_{S^1};\R) \xrightarrow{\;\pi^*\;}
  H^4(\widetilde G;\R).
\]
We claim that \((e_1^{\widetilde G})^2=\pi^*(e_1^2)\ne 0\) in
\(H^4(\widetilde G;\R)\).

First, \(e_1^2\ne 0\) in \(H^4(G_{S^1};\R)\): by Lemma~\ref{lem:diag-iota},
\(\iota_1^*(e_1^2)=e_{S^1}^2\in H^4(\Homeo_0(S^1);\R)\), which is nonzero either
by Thurston's theorem \(H^*(\Homeo_0(S^1);\R)\cong\R[e_{S^1}]\)
\cite{Thu74,McD80} or directly by evaluating on an Atiyah--Kodaira surface bundle
via the \(C^0\) Nielsen action (Lemma~\ref{lem:nielsen} below).

Second, suppose for contradiction that \(e_1^2\in\ker\pi^*\), so
\(e_1^2=e_2\smile y\) for some \(y\in H^2(G_{S^1};\R)\). By
Lemma~\ref{lem:LHS-weights} and the universal coefficient theorem over the field
\(\Q\), \(H^2(G_{S^1};\R)=\Hom_{\Q}(H_2(G_{S^1};\Q),\R)\) splits into
\(\mu_n^*\)-eigenspaces \(W_0\oplus W_1\oplus W_2\), where
\[
  W_2 \;=\; \Hom_{\Q}\Bigl(H_0\Bigl(\Homeo_0(S^1);\,\textstyle\bigwedge^2_{\Q}(V_{S^1}/\Q)\Bigr),\,\R\Bigr).
\]
Writing \(y=y_0+y_1+y_2\) with \(y_q\in W_q\) and applying \(\mu_n^*\) to
\(e_1^2=e_2\smile y\) yields
\[
  n^2 e_1^2 \;=\; e_2\smile y_0 + n\,(e_2\smile y_1) + n^2\,(e_2\smile y_2)
  \qquad (\forall\,n\in\Z).
\]
Evaluating at \(n=1,2,3\) (Vandermonde) gives \(e_1^2=e_2\smile y_2\). However,
Lemma~\ref{lem:S1-coinv} (with \(r=2\)) gives \(W_2=0\), forcing \(y_2=0\) and
contradicting \(e_1^2\ne 0\). Hence \((e_1^{\widetilde G})^2\ne 0\) in
\(H^4(\widetilde G;\R)\).

By the universal coefficient theorem over \(\Q\), there exists a class in
\(H_4(B\widetilde G;\Q)\) pairing nontrivially with \((e_1^{\widetilde G})^2\);
clearing denominators yields an integral class \(z\in H_4(B\widetilde G;\Z)\) with
\(k':=\langle(e_1^{\widetilde G})^2,z\rangle\in\Z\setminus\{0\}\). In dimension
\(4\), the integral Atiyah--Hirzebruch spectral sequence for oriented bordism
\(\Omega_4^{\SO}(X)\) \cite{Tho54} has differentials out of \(E^2_{4,0}=H_4(X;\Z)\) landing in
\(H_{4-r}(X;\Omega^{\SO}_{r-1})=0\) (since \(\Omega^{\SO}_1=\Omega^{\SO}_2=\Omega^{\SO}_3=0\)),
so the Hurewicz homomorphism \(\Omega_4^{\SO}(B\widetilde G)\to H_4(B\widetilde G;\Z)\)
is integrally surjective. Pick a closed oriented smooth \(4\)-manifold
\(M'\) and a continuous map \(f\colon M'\to B\widetilde G\) with \(f_*[M']=z\).
At least one connected component \(M^4\) of \(M'\) satisfies
\(k:=\langle(e_1^{\widetilde G})^2,f_*[M^4]\rangle\ne 0\). Letting
\(\gamma\colon\pi_1(M^4)\to\widetilde G\) be the homomorphism induced by
\(f|_{M^4}\) and setting \(\widehat\gamma_n:=\Psi\circ\mu_n\circ\gamma\),
Lemma~\ref{lem:S2-hom} gives
\(\langle\widehat\gamma_n^*(p_1),[M^4]\rangle=n^2k\) for all \(n\in\Z\).

Finally, since \(\Psi(\widetilde G)\) fixes \(N\) and \(S\), removing \(N\)
identifies \(S^2\setminus\{N\}\cong\R^2\) and yields a continuous homomorphism
\(\widetilde G^\tau\to\Homeo_+(\R^2)^\tau\simeq\SO(2)\) (by Kneser \cite{Kne26};
see also \cite{BH81}) restricting to \(\id_{\SO(2)}\) on constant rotations, so
\(e_{\R^2}\) pulls back to \(\pm e_1^{\widetilde G}\) and \(e_{\R^2}^2\) pulls
back to \((e_1^{\widetilde G})^2\), giving
\(\langle\widehat\gamma_n^*(e_{\R^2}^2),[M^4]\rangle=n^2k\).
\end{proof}

\begin{remark}[Degree \(2\) vs.\ degree \(4\) on \(\R^2\)]\label{rem:R2-torus}
On \(\R^2\setminus\{0\}=\R_t\times S^1_\theta\), the homeomorphisms
\(a_n(t,\theta):=(t,\theta+nt)\) and \(b(t,\theta):=(t+1,\theta)\) extend
continuously across \(0\) (\(t\to-\infty\)) and commute in \(\Homeo_+(\R^2)\).
Their lifts \(\widetilde a_n(t,\widetilde\theta)=(t,\widetilde\theta+nt)\) and
\(\widetilde b(t,\widetilde\theta)=(t+1,\widetilde\theta)\) to
\(\widetilde{\Homeo}_+(\R^2)\) satisfy
\([\widetilde a_n,\widetilde b](t,\widetilde\theta)=(t,\widetilde\theta+n)\),
so \(e_{\R^2}\) is already fixed-base unbounded over the \(2\)-torus \(T^2\) with
Euler numbers \(\pm n\). (This is consistent with Calegari's theorem \cite{Cal04}
that \(e_{\R^2}\) vanishes for \(C^1\) \(\Z^2\)-actions on \(\R^2\), because
\(a_n\) is not \(C^1\) at \(0\); cf.\ \cite[\S3.6]{NY25}.) By contrast, our
construction for \(e_{\R^2}^2\) in Theorem~\ref{thm:S2} uses a non-amenable base
\(M^4\); whether an amenable base such as \(T^4\) can carry a flat \(C^0\)
\(\R^2\)-bundle with \(e_{\R^2}^2\ne 0\) remains open (cf.\ \cite{Mar26}, where
vanishing of Pontryagin classes on amenable bases is established only in \(C^\infty\)).
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The boundary-germ group and the shortest path to \texorpdfstring{\(e_{S^3}\)}{e(S3)}}\label{sec:S3}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

In this section we introduce the boundary-germ fiber-rotation subgroup
\(G_{\rot}^{\germ}\le\Homeo_0(S^3)\) and give the shortest direct proof of
fixed-\(4\)-manifold unboundedness for \(e_{S^3}\), using only the \(r=1\) case of
Theorem~\ref{thm:tensor-acyc} and the explicit \(C^0\) Atiyah--Kodaira/Nielsen
cycle (requiring neither higher tensor powers \(r\ge 2\), nor Thurston's theorem
for \(S^1\), nor Hatcher's theorem for \(S^3\)).

\subsection{Setup and the embedding \texorpdfstring{\(\Phi\colon G_{\rot}\to\Homeo_0(S^3)\)}{Phi: Grot -> Homeo0(S3)}}

Let \(\overline{\D}:=\{w\in\C:|w|\le 1\}\), \(\D:=\{w\in\C:|w|<1\}\), and
\(S^1=\partial\overline{\D}=\{w\in\C:|w|=1\}\cong\R/\Z\). Model the oriented
\(3\)-sphere \(S^3=\partial B^4\subset\C^2\) radially homeomorphically as
\[
  S^3_{\max} \;:=\; \{(z,w)\in\C^2:\max(|z|,|w|)=1\}
  \;=\; V_1\cup_{T^2} V_2,
\]
where \(V_1:=S^1_z\times\overline{\D}_w\), \(V_2:=\overline{\D}_z\times S^1_w\),
and \(T^2:=V_1\cap V_2=S^1_z\times S^1_w\). Define the full fiber-rotation group
\[
  G_{\rot} \;:=\; C(\overline{\D},S^1)\rtimes\Homeo_0(\overline{\D}),
\]
with multiplication \((f_1,\phi_1)(f_2,\phi_2):=(f_1\cdot(f_2\circ\phi_1^{-1}),\,\phi_1\phi_2)\),
and define the boundary-germ subgroups:
\begin{itemize}
\item \(H^{\germ}\le\Homeo_0(\overline{\D})\): all \(\phi\in\Homeo_0(\overline{\D})\)
  for which there exist \(\varepsilon_\phi\in(0,1)\) and
  \(\bar\phi\in\Homeo_0(S^1)\) such that
  \(\phi(re^{2\pi iy})=re^{2\pi i\bar\phi(y)}\) for all
  \(r\in[1-\varepsilon_\phi,1]\) and \(y\in S^1\).
\item \(V^{\germ}\subset C(\overline{\D},\R)\): all continuous functions
  \(F\colon\overline{\D}\to\R\) for which there exist \(\varepsilon_F\in(0,1)\)
  and \(\bar F\in C(S^1,\R)\) such that \(F(re^{2\pi iy})=\bar F(y)\) for all
  \(r\in[1-\varepsilon_F,1]\) and \(y\in S^1\).
\item \(G_{\rot}^{\germ}:=(V^{\germ}/\Z)\rtimes H^{\germ}\le G_{\rot}\) (identifying
  \(V^{\germ}/\Z\subset C(\overline{\D},S^1)\) via \(F\mapsto\exp(2\pi iF)\)),
  with boundary restriction homomorphism
  \(R\colon G_{\rot}^{\germ}\to G_{S^1}\), \(R(f,\phi):=(f|_{S^1},\phi|_{S^1})\),
  and scaling endomorphisms \(\mu_n(f,\phi):=(f^n,\phi)\) (\(n\in\Z\)).
\end{itemize}
Note that \(H^{\germ}\) acts on \(V^{\germ}\) by \((\phi\cdot F)(w):=F(\phi^{-1}(w))\),
preserving the constant functions \(\Z\cdot\mathbf 1\), and \(R\) commutes with
\(\mu_n\). Let \(e_1^{\germ}\in H^2(G_{\rot}^{\germ};\Z)\) be the central-extension
class of \(0\to\Z\to V^{\germ}\rtimes H^{\germ}\to G_{\rot}^{\germ}\to 1\), and
let \(e_2^{\germ}:=\pi^*(\res^*(e_{S^1}))\in H^2(G_{\rot}^{\germ};\Z)\), where
\(\pi\colon G_{\rot}^{\germ}\to H^{\germ}\) is projection and
\(\res\colon H^{\germ}\to\Homeo_0(S^1)\) is boundary restriction. Because \(R\)
lifts to \(V^{\germ}\rtimes H^{\germ}\to V_{S^1}\rtimes\Homeo_0(S^1)\) acting as
the identity on the central \(\Z\), we have
\[
  R^*(e_1^{S^1}) \;=\; e_1^{\germ},
  \qquad
  R^*(e_2^{S^1}) \;=\; e_2^{\germ}
  \qquad\text{in }H^2(G_{\rot}^{\germ};\Z).
\]

Define \(\Phi\colon G_{\rot}\to\Homeo_0(S^3_{\max})\) by
\begin{equation}\label{eq:S3-action}
  \Phi(f,\phi)(z,w) \;:=\; \bigl(z\cdot f(\phi(w)),\;\phi(w)\bigr)
  \qquad\text{on both }V_1\text{ and }V_2.
\end{equation}
Notice that \(\Phi(G_{\rot})\) preserves the Clifford torus \(T^2\) and the Hopf
circle \(L_2:=\{0\}\times S^1_w\subset V_2\), while moving the interior of
\(\overline{\D}_w\) (and hence the complementary Hopf circle \(L_1=S^1_z\times\{0\}\)).

\begin{lemma}\label{lem:S3-hom}
The map \(\Phi\colon G_{\rot}\to\Homeo_0(S^3_{\max})\) is a well-defined
injective group homomorphism, continuous in the compact-open topology
\(\Phi^\tau\colon G_{\rot}^\tau\to\Homeo_0(S^3_{\max})^\tau\). Moreover,
\(G_{\rot}^\tau\simeq\SO(2)_z\times\SO(2)_w\), and on \(G_{\rot}^{\germ}\) we
have in \(H^4(G_{\rot}^{\germ};\Z)\):
\[
  \Phi^*(e_{S^3}) \;=\; +\,e_1^{\germ}\smile e_2^{\germ},
  \qquad
  \Phi^*(p_1) \;=\; (e_1^{\germ})^2 + (e_2^{\germ})^2,
\]
and hence
\((\Phi\circ\mu_n)^*(e_{S^3})=n\,(e_1^{\germ}\smile e_2^{\germ})\) and
\((\Phi\circ\mu_n)^*(p_1)=n^2(e_1^{\germ})^2+(e_2^{\germ})^2\) for all \(n\in\Z\).
\end{lemma}

\begin{proof}
On \(V_1\), \(|z|=1\) implies \(|z\cdot f(\phi(w))|=1\) and \(|\phi(w)|\le 1\); on
\(V_2\), \(|w|=1\) implies \(|\phi(w)|=1\) and \(|z\cdot f(\phi(w))|=|z|\le 1\)
(continuous at \(z=0\) since \(|f|=1\)). The two formulas agree on \(T^2=V_1\cap V_2\),
and direct substitution gives
\(\Phi(f_1,\phi_1)\circ\Phi(f_2,\phi_2)=\Phi(f_1\cdot(f_2\circ\phi_1^{-1}),\phi_1\phi_2)\),
with inverse \(\Phi(f^{-1}\circ\phi,\phi^{-1})\). If \(\Phi(f,\phi)=\id\),
evaluating on \(V_1\) gives \(\phi=\id\) and then \(f\equiv 1\), so \(\Phi\) is
injective. Since \(\overline{\D}\) and \(S^3_{\max}\) are compact Hausdorff, the
compact-open topology is the uniform topology, in which \(\Phi^\tau\) is clearly
continuous.

Because \(\overline{\D}\) is contractible,
\(C(\overline{\D},S^1)^\tau=C(\overline{\D},\R)^\tau/\Z\) deformation retracts
onto the constant rotations \(\SO(2)_z\) via
\((1-s)F+sF(0)\mathbf 1\bmod\Z\). By Kneser's theorem \cite{Kne26} and the Alexander trick,
\(\Homeo_0(\overline{\D})^\tau\simeq\Homeo_0(S^1)^\tau\simeq\SO(2)_w\). Thus
the inclusion \(\SO(2)_z\times\SO(2)_w\hookrightarrow G_{\rot}^\tau\) is a
homotopy equivalence (in particular \(G_{\rot}^\tau\) is path-connected, so
\(\Phi(G_{\rot})\subset\Homeo_0(S^3_{\max})\)).

Under \(\Phi^\tau\), the subgroup \(\SO(2)_z\times\SO(2)_w\) acts by
\((e^{2\pi i\alpha},e^{2\pi i\beta})\cdot(z,w)=(e^{2\pi i\alpha}z,e^{2\pi i\beta}w)\),
which is the standard maximal torus \(T^2\hookrightarrow\U(2)\hookrightarrow\SO(4)\hookrightarrow\Homeo_0(S^3_{\max})^\tau\).
In \(H^*(B(\SO(2)_z\times\SO(2)_w);\Z)=\Z[x_1,x_2]\) (with both \(x_1,x_2\)
using the same orientation convention for \(0\to\Z\to\R\to\SO(2)\to 1\)), the
universal complex rank-\(2\) bundle \(L_1\oplus L_2\) has
\(e(L_1\oplus L_2)=+x_1x_2\) and \(p_1(L_1\oplus L_2)=x_1^2+x_2^2\).
Finally, by naturality for central extensions of topological groups made discrete
(cf.\ \cite{Mil83}), the discrete central extension
\(0\to\Z\to V^{\germ}\rtimes H^{\germ}\to G_{\rot}^{\germ}\to 1\) is the
restriction along \(G_{\rot}^{\germ,\delta}\to G_{\rot}^\tau\) of the topological
covering extension
\(0\to\Z\to C(\overline{\D},\R)^\tau\rtimes\Homeo_0(\overline{\D})^\tau\to G_{\rot}^\tau\to 1\)
(whose restriction to \(\SO(2)_z\times\SO(2)_w\) is \(0\to\Z\to\R_z\times\SO(2)_w\to T^2\to 1\)),
and similarly \(e_2^{\germ}\) is pulled back from the covering extension
\(0\to\Z\to\widetilde{\Homeo}_0(S^1)^\tau\to\Homeo_0(S^1)^\tau\to 1\). Both have
deck generator \(T_1\), so their signs relative to \(x_1,x_2\) agree and cancel in
both \(x_1x_2\) and \(x_1^2+x_2^2\). The scaling formulas follow from
\(\mu_n^*(e_1^{\germ})=ne_1^{\germ}\) and \(\mu_n^*(e_2^{\germ})=e_2^{\germ}\).
\end{proof}

\begin{remark}[Smooth compatibility across the Clifford torus]\label{rem:smooth-Phi}
When \((f,\phi)\in G_{\rot}^{\germ}\) are \(C^r\)-smooth (\(1\le r\le\infty\)),
conjugating \(\Phi(f,\phi)\) by the radial homeomorphism
\(\rho\colon S^3_{\mathrm{round}}\to S^3_{\max}\) removes the corner at \(T^2\):
in a collar neighborhood of \(T^2\) where \(r_2/r_1\in[1-\varepsilon,1]\), the
germ condition ensures that \(\phi\) preserves the radial coordinate and \(f\)
depends only on the angle, so \(\rho^{-1}\circ\Phi(f,\phi)\circ\rho\) preserves
\((r_1,r_2)\) and acts smoothly on both sides of \(T^2\) (and at \(L_2\) and
\(L_1\)). Thus \(\Phi\) restricts to a homomorphism into
\(\Diff^r_0(S^3_{\mathrm{round}})\) for every \(r\ge 0\).
\end{remark}

\subsection{Boundary restriction and the shortest proof for \texorpdfstring{\(e_{S^3}\)}{e(S3)}}

\begin{lemma}[Boundary restriction in degree \(r=1\)]\label{lem:B-r1}
Boundary restriction induces the following isomorphisms for every \(k\ge 0\):
\[
  H_k(H^{\germ};\Q)\xrightarrow{\;\sim\;} H_k(\Homeo_0(S^1);\Q),
  \qquad
  H_k(H^{\germ};V^{\germ})\xrightarrow{\;\sim\;} H_k(\Homeo_0(S^1);V_{S^1}),
\]
and consequently
\(H_k(H^{\germ};V^{\germ}/\Q)\xrightarrow{\sim} H_k(\Homeo_0(S^1);V_{S^1}/\Q)\).
\end{lemma}

\begin{proof}
Boundary restriction \(\res\colon H^{\germ}\to\Homeo_0(S^1)\) is surjective
(split by radial coning \(\bar\phi\mapsto\mathrm{cone}(\bar\phi)\)), with kernel
\(K:=\ker\res=\Homeo_c(\D)\cong\Homeo_c(\R^2)\). Similarly,
\(\res\colon V^{\germ}\to V_{S^1}\) is surjective with kernel
\(C_c(\D,\R)\cong C_c(\R^2,\R)\).

For trivial \(\Q\)-coefficients, Mather's theorem \cite{Mat71} gives
\(H_q(K;\Q)=0\) for all \(q>0\) and \(H_0(K;\Q)=\Q\), so the
Lyndon--Hochschild--Serre spectral sequence of
\(1\to K\to H^{\germ}\to\Homeo_0(S^1)\to 1\) collapses to the first isomorphism
(a germ variant of McDuff's theorem \cite{McD80}; cf.\ \cite[\S1.B]{MN23}).

For \(V^{\germ}\)-coefficients, the short exact sequence
\(0\to C_c(\D,\R)\to V^{\germ}\to V_{S^1}\to 0\) has \(H_q(K;C_c(\D,\R))=0\) for
all \(q\ge 0\) by Theorem~\ref{thm:tensor-acyc} (\(d=2,r=1\)). Its long exact
sequence in \(K\)-homology therefore gives
\(H_q(K;V^{\germ})\xrightarrow{\sim} H_q(K;V_{S^1})\cong H_q(K;\Q)\otimes_{\Q} V_{S^1}\)
(since \(K\) acts trivially on \(V_{S^1}\)), which equals \(V_{S^1}\) for \(q=0\)
and \(0\) for \(q>0\). The Lyndon--Hochschild--Serre spectral sequence collapses
to the second isomorphism. Finally, applying the five lemma to the morphism of
long exact homology sequences induced by \(0\to\Q\to V\to V/\Q\to 0\) gives the
isomorphism on \(V/\Q\)-coefficients.
\end{proof}

\begin{lemma}[Explicit \(C^0\) cycle detecting \(e_{S^1}^2\)]\label{lem:nielsen}
There exist a closed connected oriented smooth \(4\)-manifold \(E^4\) (an
Atiyah--Kodaira surface bundle with signature \(\sigma(E^4)\ne 0\)) and a
homomorphism \(\alpha_{\mathrm{Niel}}\colon\pi_1(E^4)\to\Homeo_0(S^1)\) such that
\[
  \bigl\langle\alpha_{\mathrm{Niel}}^*(e_{S^1}^2),[E^4]\bigr\rangle
  \;=\; 3\,\sigma(E^4) \;\ne\; 0.
\]
\end{lemma}

\begin{proof}
Let \(\Sigma_g\to E^4\to\Sigma_h\) (\(g,h\ge 2\)) be an Atiyah--Kodaira smooth
surface bundle \cite{Kod67,Ati69} with nonzero signature \(\sigma(E^4)\ne 0\). Conjugation in
\(1\to\pi_1(\Sigma_g)\to\pi_1(E^4)\to\pi_1(\Sigma_h)\to 1\) yields the Nielsen
action \(\alpha_{\mathrm{Niel}}\colon\pi_1(E^4)\to\Homeo_+(\partial_\infty\pi_1(\Sigma_g))
\cong\Homeo_0(S^1)\). The bundle \(E^4\times_{\Sigma_h}E^4\to E^4\) has the
diagonal section; its pointed monodromy is the conjugation action in this
extension, and its vertical tangent bundle along the section is
\(T^{\mathrm{vert}}E^4\) (cf.~\cite[\S4 and Lemma~5.1]{Mor87}). The Nielsen
action of \(\Diff_+(\Sigma_g,*)\) factors through the discrete pointed mapping
class group, so naturality identifies the Euler class of the associated flat
circle bundle with the pullback of the topological Euler class along this
factorization. The comparison of the pointed Nielsen action with
the vertical Euler class \cite[Proposition~3.1]{BJM25}, attributed there in the
compact case to \cite[Proposition~4-1]{Mor88}, therefore gives
\(\alpha_{\mathrm{Niel}}^*e_{S^1}=\pm e(T^{\mathrm{vert}}E^4)\). Here the
Nielsen action is the boundary action of the pointed mapping class group, and
the sign depends only on orientation conventions. Both base and fiber are
aspherical, so \(E^4\) is aspherical and we identify its cohomology with that
of \(\pi_1(E^4)\). Put \(e=e(T^{\mathrm{vert}}E^4)\). Since
\(TE^4\cong T^{\mathrm{vert}}E^4\oplus\pi^*T\Sigma_h\), we have
\(p_1(TE^4)=e^2\), so the Hirzebruch signature theorem gives
\(\langle e^2,[E^4]\rangle=3\sigma(E^4)\ne 0\). The boundary action is used
here only as an action by orientation-preserving circle homeomorphisms.
\end{proof}

\begin{proposition}[Shortest path to fixed-base unboundedness of \(e_{S^3}\)]\label{prop:shortest-eS3}
There exist a closed connected oriented smooth \(4\)-manifold \(M^4\), a nonzero
integer \(k\in\Z\setminus\{0\}\), and homomorphisms
\(\widehat\gamma_n=\Phi\circ\mu_n\circ\gamma\colon\pi_1(M^4)\to\Homeo_0(S^3)\)
(\(n\in\Z\)) whose associated flat oriented \(C^0\) \(S^3\)-bundles have Euler
numbers \(nk\).
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:LHS-weights} (at \(m=4,q=1\)) and Lemma~\ref{lem:B-r1} (which
uses Theorem~\ref{thm:tensor-acyc} only for \(r=1\) and \(q\le 3\)), boundary
restriction \(R\colon G_{\rot}^{\germ}\to G_{S^1}\) induces an isomorphism on
the weight-\(1\) eigenspaces:
\[
  R_*\colon H_4(G_{\rot}^{\germ};\Q)_{(1)}
  \cong H_3(H^{\germ};V^{\germ}/\Q)
  \xrightarrow{\;\sim\;}
  H_3(\Homeo_0(S^1);V_{S^1}/\Q)
  \cong H_4(G_{S^1};\Q)_{(1)}.
\]
Let \(z:=(\iota_1\circ\alpha_{\mathrm{Niel}})_*[E^4]\in H_4(G_{S^1};\Q)\), using
Lemmas~\ref{lem:diag-iota} and~\ref{lem:nielsen}, and let \(z_{(1)}\) be its
weight-\(1\) component. Because \(\mu_n^*(e_1^{S^1}\smile e_2^{S^1})=n(e_1^{S^1}\smile e_2^{S^1})\)
annihilates all weights \(q\ne 1\), we have
\[
  \bigl\langle e_1^{S^1}\smile e_2^{S^1},\,z_{(1)}\bigr\rangle
  \;=\; \bigl\langle e_1^{S^1}\smile e_2^{S^1},\,z\bigr\rangle
  \;=\; \bigl\langle e_{S^1}^2,\,(\alpha_{\mathrm{Niel}})_*[E^4]\bigr\rangle
  \;=\; 3\sigma(E^4) \;\ne\; 0.
\]
Let \(\widehat z:=R_*^{-1}(z_{(1)})\in H_4(G_{\rot}^{\germ};\Q)_{(1)}\). Since
\(R^*(e_1^{S^1}\smile e_2^{S^1})=e_1^{\germ}\smile e_2^{\germ}\), we obtain
\(\langle e_1^{\germ}\smile e_2^{\germ},\widehat z\rangle=3\sigma(E^4)\ne 0\).
Clearing denominators gives an integral class whose image in rational homology is
\(N\widehat z\) for some integer \(N>0\).
As in the proof of Theorem~\ref{thm:S2}, integral surjectivity of
\(\Omega_4^{\SO}(BG_{\rot}^{\germ})\to H_4(BG_{\rot}^{\germ};\Z)\) and passing to
a connected component yields a closed connected oriented smooth \(4\)-manifold
\(M^4\) and \(\gamma\colon\pi_1(M^4)\to G_{\rot}^{\germ}\) with
\(k:=\langle e_1^{\germ}\smile e_2^{\germ},\gamma_*[M^4]\rangle\ne 0\). By
Lemma~\ref{lem:S3-hom}, \(\widehat\gamma_n:=\Phi\circ\mu_n\circ\gamma\) has Euler
number \(nk\).
\end{proof}

\begin{remark}[Invariant measures and cochain obstruction]\label{rem:measure}
Why must any representation \(\gamma\colon\pi_1(M^4)\to G_{\rot}^{\germ}\) with
\(\gamma^*(e_1^{\germ}\smile e_2^{\germ})\ne 0\) move the interior of
\(\overline{\D}\) non-trivially? If \(\gamma(\pi_1(M^4))\) preserves a Borel
probability measure \(m\) on \(\overline{\D}\) (for example, a Dirac mass at a
fixed point, as occurs for radial coning \(\mathrm{cone}\circ\alpha\)), then
\((F,\phi)\mapsto\int_{\overline{\D}}F\,dm\) is an equivariant \(\Q\)-linear
retraction of \(V^{\germ}\to\R\) sending \(\mathbf 1\mapsto 1\), which splits the
pulled-back central extension rationally and forces \(\gamma^*(e_1^{\germ})=0\)
in \(H^2(M^4;\R)\) (cf.\ \cite{HT75} and \cite[Theorem~1.3]{Man20}).

On the boundary group \(\Gamma_1:=\Homeo_0(S^1)\), the non-existence of any
cohomology lift of \(e_{S^1}\) through
\(\ev_1\colon H^k(\Gamma_1;V_{S^1}^*)\to H^k(\Gamma_1;\R)\)
(where \(V_{S^1}^*=\Hom_{\Q}(V_{S^1},\R)\) and \(\ev_1(\lambda)=\lambda(\mathbf 1)\))
has a three-line cochain proof: pick a set-theoretic section
\(\phi\mapsto\widetilde\phi\) of \eqref{eq:S1-ext} with Euler cocycle
\(c\in Z^2(\Gamma_1;\Z)\) and set \(U(\phi):=U_{\widetilde\phi}\in C^1(\Gamma_1;V_{S^1})\).
Then \(\delta U=c\cdot\mathbf 1\), so for any cocycle \(x\in Z^k(\Gamma_1;V_{S^1}^*)\),
the invariant pairing \(V_{S^1}^*\otimes V_{S^1}\to\R\) gives
\[
  \delta(x\smile U) \;=\; (-1)^k\,x\smile(c\cdot\mathbf 1)
  \;=\; (-1)^k\,\ev_1(x)\smile c.
\]
Hence \(\ev_1(x)\smile e_{S^1}=0\) in \(H^{k+2}(\Gamma_1;\R)\); since
\(H^*(\Gamma_1;\R)=\R[e_{S^1}]\) is an integral domain, \(\ev_1\equiv 0\) in every
degree \(k\ge 0\).
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Full homology isomorphism, all spheres \texorpdfstring{\(S^n\) (\(n\ge 3\))}{Sn (n >= 3)}, and Question~7.4}\label{sec:main}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

We now deploy the full strength of Theorem~\ref{thm:tensor-acyc} (arbitrary
\(r\ge 1\)) to prove Theorem~\ref{thm:engine}(2), Theorem~\ref{thm:main}, and
Corollary~\ref{cor:Q74}.

\begin{proof}[Proof of Theorem~\ref{thm:engine}(2)]
Consider the short exact sequence of \(H^{\germ}\)-modules over \(\Q\):
\[
  0 \longrightarrow A \longrightarrow B \longrightarrow C \longrightarrow 0,
\]
where \(A:=C_c(\D,\R)\), \(B:=V^{\germ}/\Q\), and \(C:=V_{S^1}/\Q\) (exactness
uses \(C_c(\D,\R)\cap\Q\cdot\mathbf 1=\{0\}\)). Fix \(q\ge 0\). The canonical
\(H^{\germ}\)-equivariant exterior-power filtration
\[
  \textstyle\bigwedge^q_{\Q} B = F_0 \supset F_1 \supset \cdots \supset F_q \supset F_{q+1} = 0,
  \qquad
  F_a := \operatorname{Im}\Bigl(\textstyle\bigwedge^a_{\Q} A\otimes_{\Q}\bigwedge^{q-a}_{\Q} B
    \longrightarrow \bigwedge^q_{\Q} B\Bigr),
\]
has canonical associated graded quotients
\(F_a/F_{a+1}\cong\bigwedge^a_{\Q} A\otimes_{\Q}\bigwedge^{q-a}_{\Q} C\)
(\(0\le a\le q\)). Let \(K:=\ker(\res\colon H^{\germ}\to\Homeo_0(S^1))=\Homeo_c(\D)\).
Because \(K\) acts trivially on the \(\Q\)-vector space \(\bigwedge^{q-a}_{\Q} C\),
for every \(a\ge 1\) and every \(p\ge 0\) we have
\[
  H_p\bigl(K;\,F_a/F_{a+1}\bigr)
  \;\cong\; H_p\Bigl(K;\,\textstyle\bigwedge^a_{\Q} A\Bigr)\otimes_{\Q}\bigwedge^{q-a}_{\Q} C
  \;=\; 0
\]
by Theorem~\ref{thm:tensor-acyc} (with \(d=2\) and \(r=a\)). Descending induction
from \(a=q\) down to \(a=1\) using the long exact sequences of
\(0\to F_{a+1}\to F_a\to F_a/F_{a+1}\to 0\) yields \(H_p(K;F_1)=0\) for all
\(p\ge 0\). Hence the quotient map \(\bigwedge^q_{\Q} B\to\bigwedge^q_{\Q} C\)
induces isomorphisms
\[
  H_p\Bigl(K;\,\textstyle\bigwedge^q_{\Q} B\Bigr)
  \xrightarrow{\;\sim\;} H_p\Bigl(K;\,\textstyle\bigwedge^q_{\Q} C\Bigr)
  \;\cong\; H_p(K;\Q)\otimes_{\Q}\textstyle\bigwedge^q_{\Q} C
  \;=\; \begin{cases}
    \bigwedge^q_{\Q} C & p=0,\\
    0 & p>0
  \end{cases}
\]
by Mather's theorem \cite{Mat71}. The Lyndon--Hochschild--Serre spectral sequence
for \(1\to K\to H^{\germ}\to\Homeo_0(S^1)\to 1\) with coefficients
\(\bigwedge^q_{\Q} B\) therefore collapses on the zero fiber-homology row, giving isomorphisms
\[
  H_s\Bigl(H^{\germ};\,\textstyle\bigwedge^q_{\Q}(V^{\germ}/\Q)\Bigr)
  \xrightarrow{\;\sim\;}
  H_s\Bigl(\Homeo_0(S^1);\,\textstyle\bigwedge^q_{\Q}(V_{S^1}/\Q)\Bigr)
  \qquad (\forall\,s,q\ge 0).
\]
By Lemma~\ref{lem:LHS-weights}, these are precisely the \(E^2\)-pages of the
first-quadrant homology Lyndon--Hochschild--Serre spectral sequences of
\(0\to V^{\germ}/\Z\to G_{\rot}^{\germ}\to H^{\germ}\to 1\) and
\(0\to V_{S^1}/\Z\to G_{S^1}\to\Homeo_0(S^1)\to 1\). By the spectral sequence
comparison theorem, \(R_*\colon H_k(G_{\rot}^{\germ};\Q)\to H_k(G_{S^1};\Q)\) is
an isomorphism for every \(k\ge 0\). Dualizing into \(\R\) via the universal
coefficient theorem over \(\Q\) gives the ring isomorphism
\(R^*\colon H^*(G_{S^1};\R)\xrightarrow{\sim} H^*(G_{\rot}^{\germ};\R)\).
\end{proof}

\begin{corollary}[Polynomial injectivity and simultaneous \(e_{S^3},p_1\)]\label{cor:poly-inj}
The graded ring homomorphism \(\R[x_1,x_2]\to H^*(G_{\rot}^{\germ};\R)\) sending
\(x_1\mapsto e_1^{\germ}\) and \(x_2\mapsto e_2^{\germ}\) is injective. Moreover,
on a single closed connected oriented smooth \(4\)-manifold \(M^4\), the family
\(\widehat\gamma_n=\Phi\circ\mu_n\circ\gamma\colon\pi_1(M^4)\to\Homeo_0(S^3)\)
can be chosen so that simultaneously
\[
  \bigl\langle\widehat\gamma_n^*(e_{S^3}),[M^4]\bigr\rangle \;=\; 3N\sigma(E^4)\,n,
  \qquad
  \bigl\langle\widehat\gamma_n^*(p_1),[M^4]\bigr\rangle \;=\; 3N\sigma(E^4)\,(n^2+1)
\]
for some integer \(N>0\) and all \(n\in\Z\).
\end{corollary}

\begin{proof}
Let \(\sum_{a+b=d} c_{a,b}(e_1^{\germ})^a(e_2^{\germ})^b=0\) in
\(H^{2d}(G_{\rot}^{\germ};\R)\) with \(c_{a,b}\in\R\). Applying \(\mu_m^*\) for
\(m=1,2,\dots,d+1\) yields \(\sum_{a=0}^d m^a c_{a,d-a}(e_1^{\germ})^a(e_2^{\germ})^{d-a}=0\);
by Vandermonde, \(c_{a,d-a}(e_1^{\germ})^a(e_2^{\germ})^{d-a}=0\) for every \(a\).
By Theorem~\ref{thm:engine}(2) and Lemma~\ref{lem:diag-iota},
\[
  \iota_1^*\bigl((R^*)^{-1}\bigl((e_1^{\germ})^a(e_2^{\germ})^b\bigr)\bigr)
  \;=\; \iota_1^*\bigl((e_1^{S^1})^a(e_2^{S^1})^b\bigr)
  \;=\; e_{S^1}^{a+b} \;\ne\; 0
  \qquad\text{in }H^{2(a+b)}(\Homeo_0(S^1);\R),
\]
where \(e_{S^1}^{a+b}\ne 0\) by Thurston's theorem
\(H^*(\Homeo_0(S^1);\R)\cong\R[e_{S^1}]\) \cite{Thu74,McD80}. Hence
\((e_1^{\germ})^a(e_2^{\germ})^b\ne 0\), forcing \(c_{a,d-a}=0\) for all \(a\).

For the simultaneous \(e_{S^3},p_1\) statement, take
\(z:=R_*^{-1}((\iota_1\circ\alpha_{\mathrm{Niel}})_*[E^4])\in H_4(G_{\rot}^{\germ};\Q)\),
clear denominators and choose an integral class mapping to \(Nz\), then realize it by a connected
closed oriented smooth \(4\)-manifold \(M^4\) (connecting the components of an
integral Thom representative by oriented \(1\)-handles preserves its integral
homology class and hence its rational image \(Nz\)). Then \(\langle(e_1^{\germ})^2,Nz\rangle=\langle e_1^{\germ}e_2^{\germ},Nz\rangle
=\langle(e_2^{\germ})^2,Nz\rangle=3N\sigma(E^4)\), and Lemma~\ref{lem:S3-hom}
gives the stated formulas. (As a check,
\(p_1\pm 2e_{S^3}=3N\sigma(E^4)(n\pm 1)^2\) matches \((x_1\pm x_2)^2\).)
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:Q74}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(n\ge 3\) and set \(k:=\lfloor(n+1)/2\rfloor\ge 2\) (the rank of the maximal
torus \(T^k\subset\SO(n+1)\)). Put
\[
  \mathcal G^{\tau} \;:=\; G_{\rot}^{\tau}\times\Homeo_0(S^1)^{\tau,\,k-2},
  \qquad
  \mathcal G \;:=\; G_{\rot}^{\germ}\times\Homeo_0(S^1)^{k-2} \;\le\; \mathcal G^\tau.
\]
Write the unit odd sphere \(S^{2k-1}\subset\C^2\times\C^{k-2}\) as the join
\(S^3*(S^1)^{*(k-2)}\), with points written
\((r_0\mathbf z,r_1 e^{2\pi i\theta_1},\dots,r_{k-2}e^{2\pi i\theta_{k-2}})\)
where \(\mathbf z\in S^3\), \(\theta_j\in S^1\), \(r_j\ge 0\), and
\(r_0^2+\sum_{j=1}^{k-2}r_j^2=1\). Define the continuous join homomorphism
\[
  J\colon\Homeo_0(S^3_{\mathrm{round}})^\tau\times\Homeo_0(S^1)^{\tau,k-2}
  \longrightarrow \Homeo_0(S^{2k-1})^\tau
\]
by
\begin{align*}
  &J(h,\psi_1,\dots,\psi_{k-2})\bigl(r_0\mathbf z,r_1 e^{2\pi i\theta_1},\dots,r_{k-2}e^{2\pi i\theta_{k-2}}\bigr)\\
  &\qquad :=\; \bigl(r_0 h(\mathbf z),r_1 e^{2\pi i\psi_1(\theta_1)},\dots,r_{k-2}e^{2\pi i\psi_{k-2}(\theta_{k-2})}\bigr).
\end{align*}
Let \(\rho\colon S^3_{\mathrm{round}}\to S^3_{\max}\) be the \(T^2\)-equivariant
radial homeomorphism from Remark~\ref{rem:smooth-Phi}, and set
\(\widetilde\Phi^\tau(g):=\rho^{-1}\circ\Phi^\tau(g)\circ\rho\) in
\(\Homeo_0(S^3_{\mathrm{round}})^\tau\).
When \(n=2k-1\) is odd, set
\(\Psi^\tau:=J\circ(\widetilde\Phi^\tau\times\id)\) mapping \(\mathcal G^\tau\)
into \(\Homeo_0(S^n)^\tau\);
when \(n=2k\ge 4\) is even, compose further with the unreduced suspension
\(\Sigma\colon\Homeo_0(S^{2k-1})^\tau\to\Homeo_0(S^{2k})^\tau\) (fixing the two
suspension poles) and set
\(\Psi^\tau:=\Sigma\circ J\circ(\widetilde\Phi^\tau\times\id)\).
Since \(\mathcal G^\tau\) is path-connected and \(\Psi^\tau\) is continuous, its
image lies in \(\Homeo_0(S^n)\). Write \(\Psi^\delta\colon\mathcal G\to\Homeo_0(S^n)^\delta\)
for the restriction to \(\mathcal G\).

\emph{Step 1: Factorization through \(B\SO(n+1)\).}
By Lemma~\ref{lem:S3-hom} and \(\Homeo_0(S^1)^\tau\simeq\SO(2)\), the inclusion
of the maximal torus \(T^k=\SO(2)^k\hookrightarrow\mathcal G^\tau\) is a homotopy
equivalence, and \(\Psi^\tau|_{T^k}\) is precisely the standard block-diagonal
linear inclusion \(T^k\hookrightarrow\SO(n+1)\xrightarrow{i}\Homeo_0(S^n)^\tau\)
(adding a trivial \(\R\)-summand when \(n=2k\) is even). Consequently,
\(B\mathcal G^\tau\simeq BT^k\to B\Homeo_0(S^n)^\tau\) factors through
\(B\SO(n+1)\). Write \(H^*(BT^k;\R)=\R[x_1,\dots,x_k]\) with \(\deg(x_j)=2\)
(so the cohomology degree-\(2d\) subspace \(\R[x_1,\dots,x_k]_{2d}\) is spanned by
monomials \(x^{\mathbf b}\) of polynomial degree \(|\mathbf b|=d\)), choosing each
\(x_j\) to be the topological covering-extension class of
\(0\to\Z\to\R\to\SO(2)_j\to 1\) with deck generator \(T_1\). Note that relative to
the first Chern class \(c_1\) of the universal line bundle on \(B\SO(2)\), we have
\(x_j=\varepsilon c_1\) for a single common sign \(\varepsilon\in\{\pm 1\}\), so
every Pontryagin class \(p_m\) is unaffected while \(e_{S^{2k-1}}\) agrees with
\(x_1\cdots x_k\) up to \(\varepsilon^k\) (harmless for nonconstancy and
unboundedness). For any \(\alpha\in H^{2d}(B\Homeo_0(S^n)^\tau;\R)\), the pullback
\((\Psi^\tau)^*(\alpha)\in H^{2d}(B\mathcal G^\tau;\R)\cong\R[x_1,\dots,x_k]_{2d}\)
depends only on \(i^*\alpha\in H^{2d}(B\SO(n+1);\R)\): it is literally the
restriction
\[
  P_\alpha(x_1,\dots,x_k) \;:=\; (i^*\alpha)|_{BT^k}
  \;\in\; H^{2d}(B\SO(n+1);\R) \;\subset\; \R[x_1,\dots,x_k],
\]
where \(H^*(B\SO(n+1);\R)\hookrightarrow\R[x_1,\dots,x_k]\) is injective with
image contained in the \(S_k\)-invariant polynomials (namely
\(\R[p_1,\dots,p_{k-1},e]\) for \(n=2k-1\) and \(\R[p_1,\dots,p_k]\) for \(n=2k\)).
By commutativity of the square comparing discrete and topological classifying
spaces (cf.\ \cite{Mil83}),
\((\Psi^\delta)^*(\iota_\delta^*\alpha)\in H^{2d}(\mathcal G;\R)\) is the image
of \(P_\alpha(x_1,\dots,x_k)\) under the ring homomorphism
\[
  \kappa\colon\R[x_1,\dots,x_k] \longrightarrow H^*(\mathcal G;\R),
  \qquad (x_1,x_2,x_3,\dots,x_k)\longmapsto (e_1^{\germ},e_2^{\germ},e_{S^1}^{(3)},\dots,e_{S^1}^{(k)}).
\]

\emph{Step 2: Monomial independence and dual rational cycles.}
By Corollary~\ref{cor:poly-inj}, \(\R[x_1,x_2]\hookrightarrow H^*(G_{\rot}^{\germ};\R)\)
is injective; by Thurston's theorem \cite{Thu74,McD80},
\(\R[x_j]\xrightarrow{\sim} H^*(\Homeo_0(S^1);\R)\) for \(3\le j\le k\). Because
the cohomology cross product over a field is injective (in fact an isomorphism
here, since \(H_*(\Homeo_0(S^1);\Q)\) is finite-dimensional in every degree),
\(\kappa\colon\R[x_1,\dots,x_k]\hookrightarrow H^*(\mathcal G;\R)\) is injective.
In particular, the finitely many monomials of polynomial degree \(d\)
(cohomology degree \(2d\)),
\(\{\kappa(x^{\mathbf b}):\mathbf b\in\Z_{\ge 0}^k,\ |\mathbf b|=d\}\), are
\(\Q\)-linearly independent in
\(H^{2d}(\mathcal G;\Q)\cong\Hom_{\Q}(H_{2d}(\mathcal G;\Q),\Q)\).

Let \(\mathcal A:=\{\mathbf a=(a_1,\dots,a_k)\in\Z_{\ge 0}^k : \sum_{j=1}^k a_j=d,\ a_1\ge 1\}\).
Because the evaluation map \(H_{2d}(\mathcal G;\Q)\to\Q^{\{\mathbf b:|\mathbf b|=d\}}\)
is surjective, for each \(\mathbf a\in\mathcal A\) there exists a rational homology
class \(z_{\mathbf a}\in H_{2d}(\mathcal G;\Q)\) satisfying
\[
  \bigl\langle\kappa(x^{\mathbf b}),\,z_{\mathbf a}\bigr\rangle \;=\; \delta_{\mathbf a,\mathbf b}
  \qquad (\forall\,\mathbf b\text{ with }|\mathbf b|=d).
\]
Note that for any real linear combination \(P_\alpha=\sum_{|\mathbf b|=d}c_{\mathbf b}(\alpha)x^{\mathbf b}\)
(even with irrational coefficients \(c_{\mathbf b}(\alpha)\in\R\)), the pairing
\(H^{2d}(\mathcal G;\R)\cong\Hom_{\Q}(H_{2d}(\mathcal G;\Q),\R)\) gives
\(\langle\kappa(P_\alpha),z_{\mathbf a}\rangle=c_{\mathbf a}(\alpha)\).

\emph{Step 3: Single connected base manifold via rational Thom realization.}
By Thom's rational oriented bordism theorem \cite{Tho54} (the rational Thom spectrum
\(M\SO_{\Q}\) splits as a wedge of shifts of Eilenberg--MacLane spectra, with
multiplicities given by the ranks of the rational oriented bordism groups), the Hurewicz map
\(\Omega_{2d}^{\SO}(B\mathcal G)\otimes\Q\twoheadrightarrow H_{2d}(B\mathcal G;\Q)\)
is surjective for every space \(B\mathcal G\) and every \(2d\). (Note that
\(2d\ge 4\) automatically for any nonzero class in \(H^{>0}(B\SO(n+1);\R)\) when
\(n\ge 3\), since \(H^2(B\SO(n+1);\R)=0\).) Hence for each \(\mathbf a\in\mathcal A\)
there exist an integer \(N_{\mathbf a}\ge 1\), a closed oriented smooth
\(2d\)-manifold \(X_{\mathbf a}\), and a continuous map
\(f_{\mathbf a}\colon X_{\mathbf a}\to B\mathcal G\) with
\((f_{\mathbf a})_*[X_{\mathbf a}]=N_{\mathbf a}z_{\mathbf a}\) in
\(H_{2d}(B\mathcal G;\Q)\).

If \(X_{\mathbf a}\) is disconnected, homotope \(f_{\mathbf a}\) on each connected
component to be constant on a small embedded \(2d\)-ball (by the homotopy
extension property) and connect the components by oriented \(1\)-handles mapped to
paths in the path-connected space \(B\mathcal G\). The resulting connected closed
oriented smooth \(2d\)-manifold \(M_{\mathbf a}^{2d}\) is oriented cobordant to
\(X_{\mathbf a}\) over \(B\mathcal G\), so its classifying map
\(g_{\mathbf a}\colon M_{\mathbf a}^{2d}\to B\mathcal G\) satisfies
\((g_{\mathbf a})_*[M_{\mathbf a}^{2d}]=N_{\mathbf a}z_{\mathbf a}\) exactly.
Let \(\gamma_{\mathbf a}\colon\pi_1(M_{\mathbf a}^{2d})\to\mathcal G\) be the
induced homomorphism.

Form the single connected sum
\[
  M^{2d} \;:=\; \underset{\mathbf a\in\mathcal A}{\#}\, M_{\mathbf a}^{2d}.
\]
Because \(2d\ge 4\), the gluing spheres \(S^{2d-1}\) are simply connected, so
Seifert--van Kampen identifies
\(\pi_1(M^{2d})\cong\ast_{\mathbf a\in\mathcal A}\pi_1(M_{\mathbf a}^{2d})\).
Enumerate \(\mathcal A=\{\mathbf a^{(0)},\dots,\mathbf a^{(s-1)}\}\) and set
\(D_{\mathbf a^{(j)}}:=(d+1)^j\). Since \(1\le a_1\le d\) for every
\(\mathbf a\in\mathcal A\), base-\((d+1)\) uniqueness shows that the positive
integers \(a_1 D_{\mathbf a}\) (\(\mathbf a\in\mathcal A\)) are pairwise
distinct. For each \(\ell\in\Z\), define the homomorphism
\(\widehat\gamma_\ell\colon\pi_1(M^{2d})\to\Homeo_0(S^n)\) on the free factor
\(\pi_1(M_{\mathbf a}^{2d})\) by
\[
  \widehat\gamma_\ell|_{\pi_1(M_{\mathbf a}^{2d})}
  \;:=\; \Psi^\delta\circ\bigl(\mu_{\ell^{D_{\mathbf a}}}\times\id_{\Homeo_0(S^1)^{k-2}}\bigr)\circ\gamma_{\mathbf a}.
\]
The induced map \(M^{2d}\to B\Homeo_0(S^n)^\delta\) factors through the wedge
collapse \(M^{2d}\to\bigvee_{\mathbf a}M_{\mathbf a}^{2d}\), so
\((\widehat\gamma_\ell)_*[M^{2d}]=\sum_{\mathbf a\in\mathcal A}
(\Psi^\delta\circ(\mu_{\ell^{D_{\mathbf a}}}\times\id))_*(N_{\mathbf a}z_{\mathbf a})\)
(changing basepoints affects factor homomorphisms only by conjugation, leaving
homology pairings unchanged). Because
\((\mu_m\times\id)^*(\kappa(x^{\mathbf b}))=m^{b_1}\kappa(x^{\mathbf b})\) and
\(z_{\mathbf a}\) annihilates every \(\mathbf b\ne\mathbf a\), we obtain for
every \(\alpha\in H^{2d}(B\Homeo_0(S^n)^\tau;\R)\):
\[
  \bigl\langle\widehat\gamma_\ell^*(\iota_\delta^*\alpha),[M^{2d}]\bigr\rangle
  \;=\; \sum_{\mathbf a\in\mathcal A} N_{\mathbf a}\,c_{\mathbf a}(\alpha)\,\ell^{a_1 D_{\mathbf a}}.
\]
Finally, assume \(i^*\alpha\ne 0\). Then \(P_\alpha\in\R[x_1,\dots,x_k]_{2d}\)
is a nonzero homogeneous polynomial of degree \(d\ge 1\) invariant under all
permutations \(S_k\) of \((x_1,\dots,x_k)\). If \(P_\alpha\) did not involve
\(x_1\), \(S_k\)-invariance would imply \(P_\alpha\) involves no \(x_j\),
contradicting \(d\ge 1\). Hence \(c_{\mathbf a}(\alpha)\ne 0\) for at least one
\(\mathbf a\in\mathcal A\). Since all exponents \(a_1 D_{\mathbf a}\) are positive
and pairwise distinct, \(\ell\mapsto\langle\widehat\gamma_\ell^*(\iota_\delta^*\alpha),[M^{2d}]\rangle\)
is a nonconstant polynomial in \(\ell\).

If a positive simplicial volume is desired, take a connected sum of \(M^{2d}\)
with a closed oriented hyperbolic \(2d\)-manifold and extend every representation
trivially over the new summand. Since \(2d\ge4\), the fundamental group splits
as a free product and the evaluations are unchanged. Additivity of simplicial
volume under connected sum \cite{Gro82,Fri17} gives a positive value for the new
fixed base.

For the final claim, recall that the topological Pontryagin classes
\(p_j\in H^{4j}(B\Homeo_0(S^n)^\tau;\R)\) are pulled back along the coning
composition
\[
  B\Homeo_0(S^n)^\tau \longrightarrow B\Homeo_0(\R^{n+1})^\tau
  = B\Top_+(n+1) \longrightarrow B\Top
\]
(cf.\ \cite[\S1.4]{FFMN26}). Both these classes and the Euler class
\(e_{S^{2k-1}}\) (when \(n=2k-1\) is odd) restrict along
\(B\SO(n+1)\to B\Homeo_0(S^n)^\tau\) to the classical generators of
\(H^*(B\SO(n+1);\R)\), so the first part applies to every nonzero polynomial
combination of them.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:Q74}]
By the Thurston--McDuff theorem \cite{Thu74,McD80}, the comparison homomorphism
\[
  \iota_\delta^*\colon H^*\bigl(B\Homeo_0(S^3)^\tau;\R\bigr)
  \xrightarrow{\;\sim\;} H^*\bigl(\Homeo_0(S^3)^\delta;\R\bigr)
\]
is an isomorphism in all degrees. By Cerf's theorem \cite{Cer59} and Hatcher's
proof of the Smale conjecture \cite{Hat83} (following the exact chain used in
\cite{MN23}), \(\Homeo_0(S^3)^\tau\simeq\SO(4)\), so the restriction map
\[
  i^*\colon H^*\bigl(B\Homeo_0(S^3)^\tau;\R\bigr)
  \xrightarrow{\;\sim\;} H^*(B\SO(4);\R) \;=\; \R[e,p_1]
\]
is also an isomorphism. In particular,
\(H^{\mathrm{odd}}(\Homeo_0(S^3)^\delta;\R)=0\) and
\(H^2(\Homeo_0(S^3)^\delta;\R)=0\), so every nonzero class in
\(H^{>0}(\Homeo_0(S^3)^\delta;\R)\) has the form \(\iota_\delta^*\alpha\) with
\(i^*\alpha\ne 0\) in some even degree \(2d\ge 4\).

Suppose for contradiction that \(\iota_\delta^*\alpha=c(\beta)\) for some bounded
class \(\beta\in H^{2d}_b(\Homeo_0(S^3)^\delta;\R)\). Let \(M^{2d}\) and
\(\widehat\gamma_\ell\colon\pi_1(M^{2d})\to\Homeo_0(S^3)\) be given by
Theorem~\ref{thm:main}. By Gromov's duality pairing \cite{Gro82,Fri17},
\[
  \bigl|\bigl\langle\widehat\gamma_\ell^*(\iota_\delta^*\alpha),[M^{2d}]\bigr\rangle\bigr|
  \;=\; \bigl|\bigl\langle c(\widehat\gamma_{\ell,b}^*\beta),[M^{2d}]\bigr\rangle\bigr|
  \;\le\; \|\widehat\gamma_{\ell,b}^*\beta\|_\infty\,\|M^{2d}\|
  \;\le\; \|\beta\|_\infty\,\|M^{2d}\|
\]
for all \(\ell\in\Z\) (note that if \(\|M^{2d}\|=0\), the right-hand side is
identically \(0\)). This uniform bound contradicts the fact that
\(\ell\mapsto\langle\widehat\gamma_\ell^*(\iota_\delta^*\alpha),[M^{2d}]\rangle\)
is a nonconstant polynomial in \(\ell\).
\end{proof}

\begin{remark}[Even spheres and Bott vanishing]\label{rem:even-spheres}
For an even-dimensional sphere \(S^{2k}\), any oriented bundle of odd rank
\(2k+1\) has \(2e=0\), so the integral Euler class is \(2\)-torsion and real Euler
numbers vanish identically (cf.\ \cite[\S3.1]{Mar26}). Only Pontryagin classes
survive rationally, and Theorem~\ref{thm:main} makes all of
\(\R[p_1,\dots,p_k]_{>0}\) fixed-base unbounded for \(2k\ge 4\). By contrast,
Nariman \cite[Theorem~1.6]{Nar26} proved that every monomial in \(p_1,\dots,p_k\)
of degree \(>4k\) vanishes in \(H^*(B\Diff^\delta_+(S^{2k});\Q)\); hence in
degrees \(>4k\) our fixed-base unboundedness is a strictly \(C^0\) phenomenon.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Low-degree homology of \texorpdfstring{\(G_{S^1}\)}{G(S1)}, higher powers on \texorpdfstring{\(S^2\)}{S2}, and open problems}\label{sec:GS1}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

We now prove Part~(3) of Theorem~\ref{thm:engine} and explain the exact homological
frontier for higher powers \(p_1^k\) on \(S^2\), \(C^1\) regularity, and
Question~7.7.

\subsection{Vanishing of \texorpdfstring{\(H_1(\Homeo_0(S^1);V_{S^1}^{\otimes_{\Q} r})\)}{H1(Homeo0(S1); V tensor r)} and \texorpdfstring{\(H_2(G_{S^1};\Q)\)}{H2(G(S1); Q)}}

\begin{proof}[Proof of Theorem~\ref{thm:engine}(3)]
The \(k=0\) vanishing is Lemma~\ref{lem:S1-coinv}. For \(k=1\), write
\(\Gamma_1:=\Homeo_0(S^1)\) and \(W:=V_{S^1}^{\otimes_{\Q} r}\). By the universal
coefficient theorem over \(\Q\), it suffices to show
\(H^1(\Gamma_1;W^*)=0\), where \(W^*:=\Hom_{\Q}(W,\R)\). Let
\(D\colon\Gamma_1\to W^*\) be any derivation, i.e.\ \(D(gh)=D(g)+g\cdot D(h)\)
for all \(g,h\in\Gamma_1\).

\emph{Step 1: Local primitives.}
For every proper open arc \(I\subsetneq S^1\), we have \(I\cong\R\). Restricting
\(D\) to \(\Homeo_c(I)\le\Gamma_1\) and evaluating on
\(C_c(I,\R)^{\otimes_{\Q} r}\subset W\), Theorem~\ref{thm:tensor-acyc}
(\(d=1,k=1\)) gives \(H^1(\Homeo_c(I);(C_c(I,\R)^{\otimes_{\Q} r})^*)=0\), so
there exists \(\lambda_I\in(C_c(I,\R)^{\otimes_{\Q} r})^*\) such that
\[
  D(g)(u) \;=\; (\lambda_I - g\cdot\lambda_I)(u)
  \qquad (\forall\,g\in\Homeo_c(I),\;u\in C_c(I,\R)^{\otimes_{\Q} r}).
\]
Moreover, by Theorem~\ref{thm:tensor-acyc} (\(d=1,k=0\)),
\(H^0(\Homeo_c(I);(C_c(I,\R)^{\otimes_{\Q} r})^*)=0\), so \(\lambda_I\) is unique.

\emph{Step 2: Gluing to a global functional \(\lambda\in W^*\).}
Choose a finite continuous partition of unity \(\{\rho_1,\dots,\rho_m\}\) on
\(S^1\) such that each \(\supp(\rho_j)\) is contained in a closed arc of length
\(<\frac{1}{4r}\). For each \(\mathbf j=(j_1,\dots,j_r)\in\{1,\dots,m\}^r\), the
compact set \(K_{\mathbf j}:=\bigcup_{a=1}^r\supp(\rho_{j_a})\) has Lebesgue
measure \(<\frac{1}{4}\), so we may choose a proper open arc
\(U_{\mathbf j}\subsetneq S^1\) containing \(K_{\mathbf j}\). Define
\(\lambda\in W^*\) on pure tensors by
\[
  \lambda(f_1\otimes\cdots\otimes f_r)
  \;:=\; \sum_{\mathbf j\in\{1,\dots,m\}^r}
    \lambda_{U_{\mathbf j}}\bigl((\rho_{j_1}f_1)\otimes\cdots\otimes(\rho_{j_r}f_r)\bigr).
\]

\emph{Step 3: Compatibility on overlaps.}
We claim that \(\lambda|_{C_c(U,\R)^{\otimes_{\Q} r}}=\lambda_U\) for every proper
open arc \(U\subsetneq S^1\). Take \(f_1,\dots,f_r\in C_c(U,\R)\) and fix
\(\mathbf j\). Each product \(\rho_{j_a}f_a\) lies in \(C_c(U\cap U_{\mathbf j},\R)\).
The intersection of the proper open arcs \(U\) and \(U_{\mathbf j}\) has at most
two connected components. If it is empty, the corresponding summand is zero.
Otherwise, write it as \(C_1\sqcup C_2\), allowing \(C_2=\varnothing\).
Splitting each \(\rho_{j_a}f_a\in C_c(C_1,\R)\oplus C_c(C_2,\R)\) decomposes
\((\rho_{j_1}f_1)\otimes\cdots\otimes(\rho_{j_r}f_r)\) into pure tensors indexed
by slot patterns \(\sigma\colon\{1,\dots,r\}\to\{1,2\}\), lying in
\(\bigotimes_{a=1}^r C_c(C_{\sigma(a)},\R)\).

On each such summand, since
\(\Homeo_c(C_1)\times\Homeo_c(C_2)\le\Homeo_c(U)\cap\Homeo_c(U_{\mathbf j})\),
both \(\lambda_U\) and \(\lambda_{U_{\mathbf j}}\) have the same coboundary
\(D|_{\Homeo_c(C_1)\times\Homeo_c(C_2)}\); thus their difference
\(\lambda_U-\lambda_{U_{\mathbf j}}\) is
\(\Homeo_c(C_1)\times\Homeo_c(C_2)\)-invariant on
\(\bigotimes_{a=1}^r C_c(C_{\sigma(a)},\R)\). At least one block
\(\sigma^{-1}(\alpha)\) (\(\alpha\in\{1,2\}\)) is nonempty of size
\(1\le s\le r\); holding the remaining factors fixed, invariance under
\(\Homeo_c(C_\alpha)\) kills \(\lambda_U-\lambda_{U_{\mathbf j}}\) by
Theorem~\ref{thm:tensor-acyc} (\(d=1,k=0\), power \(s\)). Summing over
\(\sigma\) and \(\mathbf j\) gives
\[
  \lambda(f_1\otimes\cdots\otimes f_r)
  \;=\; \sum_{\mathbf j}\lambda_U\bigl((\rho_{j_1}f_1)\otimes\cdots\otimes(\rho_{j_r}f_r)\bigr)
  \;=\; \lambda_U(f_1\otimes\cdots\otimes f_r).
\]

\emph{Step 4: Fragmentation and vanishing of \(\widetilde D\).}
Replace \(D\) by the cohomologous derivation
\(\widetilde D(g):=D(g)-(\lambda-g\cdot\lambda)\). Let \(I\subset S^1\) be any
open arc of length \(<\frac{1}{4}\) and let \(g\in\Homeo_c(I)\). For any
\(f_1\otimes\cdots\otimes f_r\in W\) and any \(\mathbf j\in\{1,\dots,m\}^r\), the
compact set \(\overline I\cup K_{\mathbf j}\) has measure
\(<\frac{1}{4}+\frac{1}{4}=\frac{1}{2}<1\), so it lies inside some proper open arc
\(U\subsetneq S^1\). Since \(g\in\Homeo_c(I)\subset\Homeo_c(U)\) and
\(\lambda|_{C_c(U,\R)^{\otimes r}}=\lambda_U\), we have
\(\widetilde D(g)((\rho_{j_1}f_1)\otimes\cdots\otimes(\rho_{j_r}f_r))=0\).
Summing over \(\mathbf j\) gives \(\widetilde D(g)=0\) for every
\(g\in\Homeo_c(I)\) with \(|I|<\frac{1}{4}\).

Because \(\ker\widetilde D=\{g\in\Gamma_1:\widetilde D(g)=0\}\) is a subgroup of
\(\Gamma_1\) and the groups \(\{\Homeo_c(I):|I|<\frac{1}{4}\}\) generate
\(\Gamma_1\) (fragmentation on \(S^1\)), we conclude \(\widetilde D\equiv 0\), so
\(D\) is inner. Thus \(H_1(\Gamma_1;W)=0\).

\emph{Consequence for \(H_2(G_{S^1};\Q)\).}
By Lemma~\ref{lem:LHS-weights}, \(H_2(G_{S^1};\Q)=E^2_{2,0}\oplus E^2_{1,1}\oplus E^2_{0,2}\).
Here \(E^2_{2,0}=H_2(\Gamma_1;\Q)\cong\Q\) (Thurston--McDuff),
\(E^2_{0,2}=H_0(\Gamma_1;\bigwedge^2_{\Q}(V_{S^1}/\Q))=0\) (Lemma~\ref{lem:S1-coinv}),
and the exact sequence \(0\to\Q\to V_{S^1}\to V_{S^1}/\Q\to 0\) with
\(H_1(\Gamma_1;V_{S^1})=H_0(\Gamma_1;V_{S^1})=0\) yields
\(E^2_{1,1}=H_1(\Gamma_1;V_{S^1}/\Q)\xrightarrow{\sim} H_0(\Gamma_1;\Q)=\Q\).
Hence \(H_2(G_{S^1};\Q)\cong\Q^2\). (Similarly, in \(H_3(G_{S^1};\Q)\), weight~\(0\)
vanishes since \(H_3(\Gamma_1;\Q)=0\), weight~\(3\) vanishes by
Lemma~\ref{lem:S1-coinv}, weight~\(2\) vanishes by the exact sequence
\(0\to V_{S^1}/\Q\to\bigwedge^2_{\Q} V_{S^1}\to\bigwedge^2_{\Q}(V_{S^1}/\Q)\to 0\)
since \(H_1(\Gamma_1;\bigwedge^2_{\Q} V_{S^1})=0\) and
\(H_0(\Gamma_1;V_{S^1}/\Q)=0\), and weight~\(1\) is isomorphic to
\(H_2(\Gamma_1;V_{S^1})\) because the map \(H_2(\Gamma_1;\Q)\to H_2(\Gamma_1;V_{S^1})\)
vanishes as the dual of \(\ev_1\equiv 0\) from Remark~\ref{rem:measure}, while
surjectivity onto \(H_2(\Gamma_1;V_{S^1}/\Q)\) follows from
\(H_1(\Gamma_1;\Q)=0\).)
\end{proof}

\subsection{Exact reduction for higher powers \texorpdfstring{\(p_1^k\)}{powers of p1} on \texorpdfstring{\(S^2\)}{S2}}

\begin{proposition}[Reduction for \(p_1^k\) on \(S^2\)]\label{prop:S2-reduction}
Fix an integer \(k\ge 2\). If
\begin{equation}\label{eq:S2-vanishing}
  H_p\Bigl(\Homeo_0(S^1);\,\textstyle\bigwedge^{p+2}_{\Q} V_{S^1}\Bigr) \;=\; 0
  \qquad\text{for all } 2\le p\le 2k-2,
\end{equation}
then \((e_1^{\widetilde G})^{2k}\ne 0\) in \(H^{4k}(\widetilde G;\R)\), and
consequently \(p_1^k\in H^{4k}(\Homeo_0(S^2)^\delta;\R)\) (and
\(e_{\R^2}^{2k}\in H^{4k}(\Homeo_+(\R^2)^\delta;\R)\)) are fixed-base unbounded.
In particular, \(k=2\) reduces to the single vanishing
\(H_2(\Homeo_0(S^1);\bigwedge^4_{\Q} V_{S^1})=0\).
\end{proposition}

\begin{proof}
By the Gysin sequence of \(0\to\Z\to\widetilde G\xrightarrow{\pi}G_{S^1}\to 1\)
and Lemma~\ref{lem:LHS-weights} (comparing weight~\(2k\) under \(\mu_n^*\)), we
have \(\pi^*(e_1^{2k})=0\) if and only if \(e_1^{2k}=e_2\smile y_{2k}\) for some
\(y_{2k}\) in the weight-\(2k\) component of \(H^{4k-2}(G_{S^1};\R)\), which is
dual to \(H_{2k-2}(\Homeo_0(S^1);\bigwedge^{2k}_{\Q}(V_{S^1}/\Q))\).
For every \(q\ge 1\), the short exact sequence of \(\Homeo_0(S^1)\)-modules
\[
  0 \longrightarrow \textstyle\bigwedge^{q-1}_{\Q}(V_{S^1}/\Q)
    \xrightarrow{\;\mathbf 1\wedge-\;}
    \bigwedge^q_{\Q} V_{S^1}
    \longrightarrow \bigwedge^q_{\Q}(V_{S^1}/\Q) \longrightarrow 0
\]
induces a connecting map
\(H_p(\Homeo_0(S^1);\bigwedge^q_{\Q}(V_{S^1}/\Q))\to
H_{p-1}(\Homeo_0(S^1);\bigwedge^{q-1}_{\Q}(V_{S^1}/\Q))\) whose kernel is a
quotient of \(H_p(\Homeo_0(S^1);\bigwedge^q_{\Q} V_{S^1})\). Since
\(H_1(\Homeo_0(S^1);\bigwedge^3_{\Q} V_{S^1})=0\) already holds by
Theorem~\ref{thm:engine}(3), assuming \eqref{eq:S2-vanishing} yields a chain of
injections
\[
  H_{2k-2}\Bigl(\Homeo_0(S^1);\,\textstyle\bigwedge^{2k}_{\Q}(V_{S^1}/\Q)\Bigr)
  \hookrightarrow \cdots \hookrightarrow
  H_0\Bigl(\Homeo_0(S^1);\,\textstyle\bigwedge^2_{\Q}(V_{S^1}/\Q)\Bigr)
  \;=\; 0
\]
by Lemma~\ref{lem:S1-coinv}. Since \(\iota_1^*(e_1^{2k})=e_{S^1}^{2k}\ne 0\),
this forces \((e_1^{\widetilde G})^{2k}\ne 0\). Rational Thom realization in
dimension \(4k\) then gives fixed-base unboundedness of \(p_1^k\) on \(S^2\) and
\(e_{\R^2}^{2k}\) on \(\R^2\).
\end{proof}

\begin{conjecture}[Rational Thurston--McDuff equivalence for \(G_{S^1}\)]\label{conj:GS1}
For every \(r\ge 1\) and every \(p\ge 0\),
\(H_p(\Homeo_0(S^1);C(S^1,\R)^{\otimes_{\Q} r})=0\).
\end{conjecture}

By the exact sequence in Proposition~\ref{prop:S2-reduction},
Conjecture~\ref{conj:GS1} implies
\[
  H_p\Bigl(\Homeo_0(S^1);\,\textstyle\bigwedge^q_{\Q}(V_{S^1}/\Q)\Bigr)
  \;\cong\; H_{p-q}\bigl(\Homeo_0(S^1);\Q\bigr)
  \qquad (\forall\,p,q\ge 0),
\]
and hence \(\dim_{\Q}H_{2m}(G_{S^1};\Q)=m+1\) and \(H_{\mathrm{odd}}(G_{S^1};\Q)=0\).
Since the Vandermonde argument of Corollary~\ref{cor:poly-inj} together with
\(\iota_1^*\) already shows that
\(H^*(BT^2;\Q)=\Q[x_1,x_2]\hookrightarrow H^*(G_{S^1};\Q)\) is injective, this
dimension equality forces \(BG_{S^1}^\delta\to BG_{S^1}^\tau\simeq BT^2\) to be a
rational homology equivalence (a Thurston--McDuff theorem for the fiber-rotation
homeomorphism group of \(T^2\)). By Hamstrom's theorem \(\Homeo_0(S^2)^\tau\simeq\SO(3)\) \cite{Ham74}
and Proposition~\ref{prop:S2-reduction}, Conjecture~\ref{conj:GS1} would settle
\cite[Question~7.4]{MN23} negatively for \(n=2\) as well. A plausible approach
would be a local-to-global fat-orbit argument in the spirit of Nariman \cite{Nar20},
using Theorem~\ref{thm:tensor-acyc} (\(d=1\)) and Mather \cite{Mat71} for the
local stabilizers while tracking the winding-number components of \(C_c(A,S^1)\).

\subsection{Further open problems}

\begin{question}[The \(C^1\) fixed-base problem]\label{q:C1}
Does \(H_q(\Diff^1_c(\D);C^1_c(\D,\R))=0\) hold for \(q=1,2\)?
\end{question}

By Remark~\ref{rem:smooth-Phi}, \(\Phi\) maps the \(C^1\) boundary-germ subgroup
into \(\Diff^1_0(S^3_{\mathrm{round}})\). By Tsuboi's theorem \cite{Tsu89}
together with Smale's contractibility theorem \cite{Sma59} (and the standard
\(C^\infty\)--\(C^1\) homotopy equivalence
\(\Diff^1_c(\D)^\tau\simeq\Diff^\infty_c(\D)^\tau\simeq *\)),
\(H_*(\Diff^1_c(\D);\Q)=0\), which gives an isomorphism
\[
  H_3\bigl(H^{\germ,1};\,C^1(S^1,\R)/\Q\bigr)
  \xrightarrow{\;\sim\;}
  H_3\bigl(\Diff^1_0(S^1);\,C^1(S^1,\R)/\Q\bigr),
\]
and \(e_{S^1}^2\ne 0\) in \(H^4(\Diff^1_0(S^1);\R)\). Moreover, at \(q=0\), the
module-side packing inequality \(bs^2<1\) (disjoint discs in \(\D\)) versus \(C^1\)
convergence \(bs>1\) admits solutions with \(b\ge 3\) (for instance \(b=3\),
\(s=0.45\in(1/3,2\sqrt 3-3)\), with centers at radius \(0.535R\) leaving a central
gap for \(B_0\)); defining the \(b=3\), \(\lambda=\frac{1}{3}\) tree operator
\[
  \Phi^{(3)}(f) \;:=\; \sum_{m=1}^\infty \frac{1}{3^m}
    \sum_{w\in\{1,2,3\}^m} (\tau_w\cdot f)
\]
yields \(H_0(\Diff^\infty_c(\D);C^1_c(\D,\R))=0\) via
\(f=\sum_{j=1}^3(h-\tau_j\cdot h)\) with \(h:=\frac{1}{3}(f+\Phi^{(3)}f)\).
Consequently, a positive answer to Question~\ref{q:C1} for \(q=1,2\) would
upgrade, via the surjectivity argument of Section~\ref{sec:S3},
fixed-\(4\)-manifold unboundedness of \(e_{S^3}\) to class \(C^1\). However,
conjugate-based swindles cannot prove \(q\ge 1\) in \(C^1\), because conjugation
preserves the eigenvalues of \(Dg(x)\) near the Cantor limit set, while for
\(C^k\) with \(k\ge 2\) the packing bound \(bs^2<1\) already rules out \(bs^k>1\)
on the module side. In \(C^\infty\), even the trivial-coefficient input
\(H_2(\Diff^\infty_c(\R^2);\Q)\cong\pi_4(\overline{B\Gamma}_2^{\,\infty})\otimes\Q\)
lies in the open range of the Haefliger--Thurston conjecture \cite[\S9.1]{NY25},
and the homology spectral-sequence route in degree~\(3\) runs into
\(\pi_5(\overline{B\Gamma}_2^{\,\infty})\otimes\Q\).

\begin{question}[Explicit families over a pre-given \(4\)-manifold; \cite{MN23,NY25}]\label{q:Q77}
Can one construct an explicit family of representations
\(\rho_n\colon\pi_1(M^4)\to\Homeo_0(S^3)\) with unbounded Euler numbers over a
specific, pre-given closed oriented \(4\)-manifold \(M^4\) (for example, an
Atiyah--Kodaira surface bundle)?
\end{question}

As noted in Remark~\ref{rem:measure}, any such family landing in \(G_{\rot}^{\germ}\)
must have non-amenable \(\pi_1(M^4)\) and a disc action preserving no probability
measure on \(\overline{\D}\) (ruling out radial coning and compactly supported
interior actions). More concretely, lifting a given boundary representation
\(\iota_1\circ\alpha\colon\Gamma\to G_{S^1}\) through a chosen homomorphic disc
extension \(\hat\phi\colon\Gamma\to H^{\germ}\) encounters an obstruction class
in \(H^2(\Gamma;C_c(\D,\R))\) coming from the exact sequence
\(0\to C_c(\D,\R)\to V^{\germ}/\Z\to V_{S^1}/\Z\to 0\); for radial coning,
evaluation at the fixed center sends this obstruction to \(-\alpha^*(e_{S^1})\ne 0\).

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\end{document}